\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Horizontal approximation on stratified groups and bounded representatives on the Heisenberg group},
pdfauthor={Ziming Wang},
pdfsubject={Critical function spaces, horizontal derivatives and differential forms}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\dot F}
\newcommand{\B}{\dot B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\cM}{\mathcal M}
\newcommand{\cA}{\mathcal A}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\av}{\operatorname{avg}}
\newcommand{\Pair}[2]{\langle #1,#2\rangle}

\newcommand{\HH}{\mathbb H}
\newcommand{\cL}{\mathcal L}
\allowdisplaybreaks[1]
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\g}{\mathfrak g}
\newcommand{\kk}{\mathfrak k}
\newcommand{\zz}{\mathfrak z}
\newcommand{\calX}{\mathcal X}
\newcommand{\dd}{\mathrm d}
\newcommand{\db}{\bar\partial_b}
\newcommand{\dc}{\dd_c}
\newcommand{\cI}{\mathcal I}
\title{\bfseries Horizontal approximation on stratified groups and\\
bounded representatives on the Heisenberg group}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
Let $W$ be a nonzero proper subspace of the horizontal layer $V$ of a two-step
stratified group of homogeneous dimension $Q$. At smoothness $Q/p$, one bounded
function can approximate all first derivatives in $W$ precisely when
$p\ge\dim W+\dim[W,W]+\dim[W,V]$.
This holds for $1<p<\infty$ in the homogeneous Triebel--Lizorkin
and Besov scales, with $1\le q\le\infty$ and $1<q\le\infty$, respectively.
The criterion answers the scalar part of Open Problem~1.4 of Bousquet, Russ,
Wang and Yung~\cite{BRWY} and contradicts part of the range in
Curc\u a's public manuscript~\cite{Cur}. On the Heisenberg group we obtain bounded
representatives of the same regularity preserving the Rumin differential in
every positive degree below the top, or either tangential Cauchy--Riemann
operator in every nontrivial source degree.
\end{abstract}
\begingroup
\small
\linespread{0.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}

On the Heisenberg group $\HH^2$, consider two independent horizontal derivatives
of a function with all second horizontal derivatives in $L^3$. Can we approximate
both first derivatives in the first-order homogeneous Sobolev norm by the
corresponding derivatives of one bounded function with controlled second derivatives?
The answer depends on whether the two vector fields commute. For a commuting
pair such approximation is possible. For a noncommuting pair an obstruction
already occurs on the copy of $\HH^1$ generated by the pair.

A function of critical Sobolev regularity need not be bounded. Bourgain and Brezis
\cite{BB} proved that in $\R^d$ one bounded function suffices to approximate, in
$L^d$, any prescribed $d-1$ coordinate derivatives of a function in $\dot W^{1,d}$.
Wang and Yung~\cite[Lemma~1.7]{WY} obtained the first-order analogue on stratified
groups. With $Q$ the homogeneous dimension, their result treats all but one of the
horizontal derivatives in $L^Q$.

A related estimate of Chanillo and Van Schaftingen~\cite{CVS} controls
divergence-free horizontal $L^1$ fields against functions with horizontal
gradient in $L^Q$.

Bousquet, Russ, Wang and Yung~\cite[Theorems~1.1 and~1.2]{BRWY}
treated $\F^{d/p}_{p,q}(\mathbb R^d)$ with $1<p,q<\infty$. For the largest
integer $k<\min(p,d)$ they obtained simultaneous approximation in $k$ coordinate
directions and bounded representatives preserving the exterior derivative
in degrees $d-k,\ldots,d-1$. Only the complementary coordinate derivatives
of each coefficient enter the exterior derivative. This explains the relation
between the two results.

In Open Problem~1.4 of~\cite{BRWY} the authors ask for extensions of both
theorems to Heisenberg groups equipped with a sub-Laplacian. For the scalar
question, the \href{https://hal.science/hal-02305322v2/document}{public version hal-02305322v2} of Curc\u a~\cite{Cur} states the
analogue with $d$ replaced by the horizontal dimension. Theorem~1.3 there
treats Triebel--Lizorkin spaces for $1<p,q<\infty$ and Theorem~4.9 treats
Besov spaces for $1<p<\infty$, $1<q\le\infty$. The proof there contracts the
chosen horizontal coordinates while fixing the center. The resulting change
in the group product prevents a uniform translation estimate. We give both a
test of that estimate and counterexamples to the approximation statements.
Our comparisons with~\cite{Cur} concern the indicated public version throughout.

For forms, the question leaves the choice of differential open. We use
the Rumin differential as the contact analogue of the exterior derivative.
Baldi, Franchi and Pansu~\cite{BFP1,BFP2} studied bounded and continuous
primitives on $\HH^n$ for exact Rumin forms in degrees $2$ through $2n+1$.
The critical data space for the continuous primitive is $L^{Q/2}$ in
degree $n+1$ and $L^Q$ in the other degrees. Here we require the same
bounded primitive to retain the specified critical regularity.
We also treat the tangential Cauchy--Riemann differential $\db$ and its
adjoint $\db^*$. For first-order regularity, Wang and
Yung~\cite[Theorem~1.8 and Corollary~12.1]{WY} treated both operators
in source degrees $1,\ldots,n-1$.
Theorem~4.10 of~\cite{Cur} concerns $\db^*$ on $(0,h)$-forms for
$1\le h<\min(p,n)$ and $1<p,q<\infty$. The corresponding statement in
the thesis~\cite[Theorem~5.43]{CurTh} assumes $n\ge3$ and $1\le h<\min(p/2,n-1)$.

A direct argument for forms is useful since a suitable scalar approximation
may fail. In Euclidean space Ars\'enio~\cite{ArsA,ArsB} used duality and
the trace-free Beurling--Ahlfors transform for critical Besov and
Triebel--Lizorkin spaces. Dai, Deng, Shi, Wu and Yang~\cite{DDSWY}
proved an estimate with a Hodge projection error across the Bessel potential
scale. Their argument already uses vector masses and nested cubes
\cite[Section~4]{DDSWY}. On the group we organize the estimates
by powers of the modulus of the vector integral on each cell.
A conditional boundary estimate and localized tests allow for
the projection error. The same estimate for concentration also
underlies the positive scalar result.

\subsection{Main results}

Let $G$ be a connected, simply connected stratified Lie group with Lie algebra
$\g=V_1\oplus\cdots\oplus V_n$, $[V_1,V_j]=V_{j+1}$, $V_{n+1}=0$.
Write $V=V_1$ and $Q=\sum j\dim V_j$. Fix a nonzero proper subspace $W\subset V$
with basis $X_1,\ldots,X_k$, also regarded as left-invariant vector fields.
We use the notation
$$
1<p<\infty,\quad s=Q/p,\quad
\calX^\alpha=\F^\alpha_{p,q}(G)\quad\text{or}\quad
\calX^\alpha=\B^\alpha_{p,q}(G).
$$
For scalar approximation take $1\le q\le\infty$ for the Triebel--Lizorkin scale and $1<q\le\infty$
for the Besov scale. At the omitted Besov endpoint $q=1$ every input already
has a $C_0$ representative, as we recall below.
We say that $W$ admits approximation if for each $\epsilon>0$ there is a constant
$C_\epsilon$ such that every $u\in\calX^s$ has an approximant
$Y\in L^\infty(G)\cap\calX^s$ satisfying
\begin{equation}\label{eq:ap}
\sum_{i=1}^k\|X_i(u-Y)\|_{\calX^{s-1}}\le\epsilon\|u\|_{\calX^s},\quad
\|Y\|_\infty+\|Y\|_{\calX^s}\le C_\epsilon\|u\|_{\calX^s}.
\end{equation}
Changing the basis of $W$ changes only the constants and the choice of tolerance.

\begin{theorem}\label{th:two}
On a two-step group, $W$ admits approximation if and only if
\begin{equation}\label{eq:two}
p\ge k+\dim[W,W]+\dim[W,V] .
\end{equation}
In this range one may take $Y\in C_0(G)$ except in general for
$\B^s_{p,\infty}$.
\end{theorem}

In $\HH^d$, the bracket is $[v,w]=\omega(v,w)T$ for a symplectic form
$\omega$ and a generator $T$ of the center. A subspace $W$ is isotropic
if $\omega$ vanishes on $W\times W$. Since $\dim[W,V]=1$ for $W\ne0$,
the threshold is
$k+1$ if $W$ is isotropic and $k+2$ otherwise. In particular, $p=4/3$, $q=2$,
$s=3$ and $k=1$ on $\HH^1$ give failure in both scales within the range stated
in the HAL manuscript. We compare the definitions of the spaces in
Section~\ref{sec:analytic}. At $p=Q$ the inequality in \eqref{eq:two} always
holds for proper $W$, in agreement with~\cite{WY}.

For the free two-step group on $d\ge2$ generators and a horizontal line $W$,
the $d-1$ independent mixed brackets give the threshold $p=d$. On the
product with $\R$ the line in the added factor admits approximation for
every $p>1$. These two lines in the product generate isomorphic subgroups.

Let $\kk$ be the subalgebra generated by $W$, $K=\exp\kk$,
$\kk_j=\kk\cap V_j$ (zero above the step) and $Q_K=\sum j\dim\kk_j$. For $i\ge1$ denote by $I_i$
the span of iterated brackets of horizontal letters containing at least $i$
letters from $W$. Count a single letter as a word of length one. Define
\begin{equation}\label{eq:fil}
I_0=\g,\quad m=\sum_{i=1}^n\dim I_i .
\end{equation}
The spaces $I_i$ are graded ideals with $[I_i,I_j]\subset I_{i+j}$,
where $I_l=0$ for $l>n$. Since $\kk_j\subset I_i$ for $j\ge i$ and
$I_i\subset\bigoplus_{j\ge i}V_j$, with a strict inclusion at $i=1$, one has $Q_K\le m<Q$.

\begin{theorem}\label{th:all}
In arbitrary step, $p\ge m$ suffices for \eqref{eq:ap},
and $p\ge Q_K$ is necessary. If
\begin{equation}\label{eq:central}
[W,V]\subset \kk_2+\zz(\g),
\end{equation}
where $\zz(\g)$ is the center, the necessary and sufficient condition is
$$
p\ge m=Q_K+\dim[W,V]-\dim\kk_2 .
$$
\end{theorem}

Indeed, under \eqref{eq:central} choose a central complement $E$ to $\kk_2$
in $[W,V]$. Applying $\ad_v$, $v\in V$, to a word of length $j\ge2$ in $W$
replaces one letter by an element of $\kk_2+E$. The central terms vanish, so
$[V,\kk_j]\subset\kk_{j+1}$. Consequently $\kk\oplus E$ is an ideal and
equals $I_1$. A word of length at least three containing a letter from $W$ belongs
to $\kk$ by the same argument, writing it as a linear combination of successive
adjoints of horizontal letters applied to that letter by Jacobi. Thus
$I_i=\bigoplus_{j\ge i}\kk_j$ for $i\ge2$. This proves the formula for $m$ and
deduces Theorem~\ref{th:two} from Theorem~\ref{th:all}. If $K$ is normal, \eqref{eq:central} holds with $E=0$.

The sufficient condition gives a stronger conclusion in the Triebel--Lizorkin scale.
For $p\ge m$ and $u\in\F^s_{p,\infty}$ one can write $u=Y+V_0$ with
\begin{equation}\label{eq:mixed}
\|Y\|_\infty+\|V_0\|_{\F^s_{p,1}}\le C_\epsilon\|u\|_{\F^s_{p,\infty}},\quad
\sum_i\|X_i V_0\|_{\F^{s-1}_{p,1}}\le\epsilon\|u\|_{\F^s_{p,\infty}}.
\end{equation}
Here $\epsilon>0$ is arbitrary and $C_\epsilon$ is independent of $u$.
In \eqref{eq:mixed} one can take $Y\in C_0(G)$ even for this infinite
fine index. In the Besov scale $Y$ in \eqref{eq:ap} can be taken in $C_0$
for finite $q$. For $q=\infty$ even continuity at the identity can fail
for every sufficiently accurate bounded approximant.

For an example of step three take the Engel algebra generated by $X,Y$ with
$[X,Y]=Z$, $[X,Z]=T$, and add a horizontal letter $U$ and an independent
central letter $S$ of degree two with $[X,U]=S$. All other brackets between
basis elements vanish up to skew symmetry. For $W=\operatorname{span}(X,Y)$
we have $Q_K=7$ and $m=8$. In the original Engel algebra with $W=\R X$,
condition~\eqref{eq:central} fails since $[X,Z]\ne0$. The general bounds give
$Q_K=1$ and $m=4$ there and leave a gap.

We now specialize to $\HH^n$, with $n$ denoting the complex horizontal
dimension and $Q=2n+2$. We write $E_0^h$ for the Rumin bundle in degree $h$.
For $h\le n$ its elements are primitive horizontal forms, orthogonal to
multiples of the symplectic form. For $h>n$ they are of the form
$\theta\wedge\gamma$ with $\gamma$ horizontal and $\dd\theta\wedge\gamma=0$,
where $\theta$ is the contact form. The differential $\dc$ is induced
by exterior differentiation as recalled in Section~\ref{sec:formproof}.
For the tangential complex we use the standard complex structure on
the horizontal layer. All function space norms of forms are taken
componentwise in an invariant frame.

\begin{theorem}\label{th:forms}
Let $1<p<\infty$, $1\le q\le\infty$ and $s=Q/p$.
For each of the following operators $D$ of homogeneous order $\nu$
and each form $U\in \calX^s$ in its source degree, there is a form
$Y\in L^\infty\cap \calX^s$ with
\begin{equation}\label{eq:forms}
DY=DU,\quad
\|Y\|_\infty+\|Y\|_{\calX^s}\le C\|DU\|_{\calX^{s-\nu}} .
\end{equation}
\begin{enumerate}
\item $D=\dc$ on Rumin forms of degree $1\le h\le 2n$,
with $\nu=2$ at $h=n$ and $\nu=1$ elsewhere.
\item $D=\db$ on $(0,h)$-forms, $0\le h<n$, with $\nu=1$.
\item $D=\db^*$ on $(0,h)$-forms, $1\le h\le n$, with $\nu=1$.
\end{enumerate}
If $q<\infty$, one may take $Y\in C_0(G)$.
\end{theorem}

The data in \eqref{eq:forms} are derivatives of given potentials.
No solvability assumption for arbitrary data is implicit in the theorem.
In the two extreme complex degrees, $h=0$ for $\db$ and $h=n$ for
$\db^*$, the proof uses rapidly decreasing null solutions. In degree
zero for $\dc$, equality of derivatives forces two functions to differ
by a constant. We discuss the resulting restriction in
Section~\ref{sec:formproof}.

\subsection{Organization}

Section~\ref{sec:analytic} gives the operator estimates and the
dual formulation of approximation. Section~\ref{sec:grid} gives a common
concentration estimate for scalar and vector integrals. In Section~\ref{sec:pos}
we construct cutoffs from the bracket filtration and prove sufficiency,
including equality. Section~\ref{sec:neg} gives the subgroup obstruction and
an independent trace test on $\HH^2$. Section~\ref{sec:extra} accounts for
the additional central dimensions. Section~\ref{sec:formproof} proves the
projection estimate and applies it to both complexes.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item We fix an inner product on the first layer and use its Carnot--Carath\'eodory
distance. Write $|x|$ for distance to the identity $1_G$, $\delta_a$ for group
dilations and $dx$ for Haar measure. On a graded vector space a homogeneous
size is the sum of the $j$th roots of the Euclidean lengths in layer $j$.
\item For vector spaces $A,B\subset\g$, $[A,B]$ denotes the linear span of the
brackets. In exponential coordinates Haar measure is Lebesgue measure up to
normalization. A field $X$ acts by differentiation along $x\exp(tX)$.
The full horizontal gradient in an orthonormal frame is $\nabla_H$.
\item We use $f*g(x)=\int f(y)g(y^{-1}x)\,dy$, $r=p'$, $t=q'$ and the
Hermitian pairing linear in the first argument. In particular
$\Pair{u}f$ denotes the action of $u$ on $\bar f$. We extend a conjugate-linear
functional by applying Hahn--Banach to its conjugate and conjugating back.
The horizontal fields are real, with $X_i^*=-X_i$.
\item On $\HH^d$ our exponential coordinates have the product
$(v,t)(w,u)=(v+w,t+u+\omega(v,w)/2)$. Except in the discussion
of the Heisenberg complexes, $n$ denotes the step of $G$.
\item We write $A\lesssim B$ for $A\le CB$ and $A\sim B$ for both inequalities.
Constants may depend on the group, frame, indices and fixed kernels. Dependence
on auxiliary large parameters is indicated when it affects an absorption.
\end{itemize}

\section{Analytic preliminaries and duality}\label{sec:analytic}
\subsection{The two homogeneous scales}

Let $\cL$ be minus the sum of squares of an orthonormal frame in $V$. Choose
a real $b_0\in C_c^\infty((1/2,2))$, positive on $[3/5,5/3]$, with
$\sum_j b_0(2^{-j}\lambda)^2=1$ for $\lambda>0$. Such a function is obtained by
dividing a bump by the square root of the sum of its squared dilates.
Write $\Delta_j=b_0(2^{-j}\sqrt{\cL})$. The right convolution kernels are
$\psi_j=2^{jQ}\psi\circ\delta_{2^j}$, where $\psi$ belongs to the space
$\cS_0$ of Schwartz functions with all polynomial moments zero. On
$\cS_0'$, the tempered distributions modulo polynomials, use the norms
$$
\|u\|_{\F^\alpha_{p,q}}=\|(2^{j\alpha}\Delta_j u)_j\|_{L^p(\ell^q)},\quad
\|u\|_{\B^\alpha_{p,q}}=\|(2^{j\alpha}\Delta_j u)_j\|_{\ell^q(L^p)} .
$$
Hulanicki's functional calculus~\cite{Hul} gives the Schwartz kernel.
For any integer $M>0$, division of the annular multiplier by $\lambda^{2M}$
shows that $\psi$ is $\cL^M$ applied to another Schwartz function.
Integration by parts against polynomials gives all the cancellations.
The spectral theorem gives $u=\sum_j\Delta_j^2u$ in $L^2$ since
the only $L^2$ function with zero horizontal gradient is zero. For
$u\in\cS_0$ the series converges in Schwartz seminorms. At the fine
end Taylor expansion in the convolution variable uses the moments of
the kernel. At the coarse end expansion in the input variable uses
the moments of $u$. Since the product law is polynomial, arbitrarily
high Taylor orders absorb any fixed weights and differentiations.
Thus the identity holds on $\cS_0'$ by duality.

We use the norm equivalence and density theorems of Hu, Rottensteiner,
Ruzhansky and van Velthoven~\cite[Theorem~4.2 and Corollary~7.7]{HRRV}.
The preceding reproducing identity gives their discrete Calder\'on
condition for our choice of sub-Laplacian. At order zero,
$\F^0_{p,2}=L^p$ modulo polynomials. At nonnegative integral order
$\F^\alpha_{p,2}$ has the homogeneous horizontal Sobolev norm,
up to equivalence, by~\cite{Fol} and~\cite[Proposition~8.3]{HRRV}.
For $q<\infty$, $\cS_0$ is dense. For $q=1$ in the Besov scale,
$\|\Delta_j^2u\|_\infty\lesssim 2^{js}\|\Delta_j u\|_p$ by Young's
inequality, so the reconstruction converges uniformly in $C_0$ at
smoothness $s$. This proves the assertion about the excluded endpoint.

Write $K_j(x)=2^{jQ}(1+2^j|x|)^{-Q-2}$ and let $\cM$ be the
Hardy--Littlewood maximal operator. Write $d(x,y)=|x^{-1}y|$. For any integers $l_j$ and nonnegative
functions $F_j$, we have
\begin{equation}\label{eq:diag}
\left\|\sum_j F_j*K_{l_j}\right\|_p
\lesssim\left\|\sum_j F_j\right\|_p .
\end{equation}
Indeed $|g|*K_l\lesssim\cM g$ by summing over balls. Pair the left side
with a nonnegative function of unit $L^r$ norm and use the symmetry of $K_l$
under inversion. The corresponding supremum bound follows by applying $\cM$
to $\sup_j F_j$. Interpolation yields the diagonal bound on $L^p(\ell^q)$.
On $\ell^q(L^p)$ one uses Young's inequality. These estimates apply with
$p,r$ interchanged.

\begin{lemma}\label{lem:operator}
Let $T$ be a linear left translation invariant operator, homogeneous of order $\beta$,
so that $T(f\circ\delta_b)=b^\beta(Tf)\circ\delta_b$. Suppose $T$
and its adjoint act continuously on $\cS_0$. Then
$$
\|Tu\|_{\calX^{\alpha-\beta}}\lesssim\|u\|_{\calX^\alpha}.
$$
This applies in particular to homogeneous left-invariant differential
operators.
\end{lemma}

\begin{proof}
The kernel of $T\Delta_j$ is $2^{j\beta}$ times the normalized
dilate of $T\psi$. This follows by integrating the left translates
of $\psi_j$, first on Schwartz inputs. The almost orthogonality
estimate for two Schwartz kernels with all moments zero gives
\begin{equation}\label{eq:ao}
|K_{\Delta_i T\Delta_j}|
\le C_N2^{j\beta}2^{-N|i-j|}K_{\min(i,j)}
\end{equation}
for every $N$, by \cite[Lemma~3.1]{HRRV}. Apply this to
$\Delta_j u$, multiply by $2^{i(\alpha-\beta)}$, and sum first at
fixed difference $i-j$. The diagonal bounds and a geometric sum
give the conclusion. At a fixed output level $i$ the sum converges absolutely in $L^p$
by the geometric decay and the uniform bound for
$2^{j\alpha}\|\Delta_j u\|_p$. This identifies the distributional
limit at that level. For infinite fine index take suprema over finite
sets of output levels and then increase these sets.
\end{proof}

With $T=I$ this proves bounded synthesis
$(u_j)\mapsto\sum_j2^{-j\alpha}\Delta_j u_j$ from either unweighted
sequence space. On tests the series converges by rapid decay at both ends.
Synthesis after analysis is the identity. In particular, for the dual indices
$r,t$, where $1/\infty=0$, one has
\begin{equation}\label{eq:norm}
\|f\|_{\calX_*^{-\alpha}}\sim
\sup_{u\in\cS_0,\ \|u\|_{\calX^\alpha}\le1}|\Pair u f|
\quad(f\in\cS_0).
\end{equation}
Here $\calX_*$ uses $r,t$. The upper bound on the supremum follows
from reconstruction and H\"older. For the other direction norm the
sequence $(2^{-j\alpha}\Delta_j f)_j$ by finite sequences of smooth
compactly supported functions in the dual mixed norm. This suffices
by finite-dimensional sequence duality and increasing finite windows,
even for an infinite index. Synthesize these tests using the real
self-adjoint multipliers. Each finite synthesis is in $\cS_0$ since a
Schwartz function convolved with a kernel in $\cS_0$ has all moments zero.

\subsection{Representatives and comparison with finite moments}

Every critical space here embeds into $\B^s_{p,\infty}$. For
$u$ in the latter space, a BMO representative is
$$
\sum_{j<0}\left(\Delta_j^2u(x)-\Delta_j^2u(1_G)\right)
+\sum_{j\ge0}\Delta_j^2u(x).
$$
Indeed the horizontal gradient of a low piece has supremum at most
$C2^j\|u\|_{\B^s_{p,\infty}}$ by the kernel bound, and the high pieces
are absolutely summable in $L^p$. Splitting instead at level $J$
on a ball of radius $2^{-J}$ bounds the mean oscillation by the
geometric sums of $2^{j-J}$ below $J$ and $2^{-s(j-J)}$ above it.
Any two BMO representatives differ by a constant. If a left-invariant
differential operator of positive homogeneous order applied to a BMO function
gives a polynomial, that polynomial vanishes. Pair with a smooth
normalized average on a ball of radius $R$ and subtract the local
mean. An operator of order $\nu>0$ gives $O(R^{-\nu})$ uniformly
in the center, for any fixed normalized
smooth averaging kernel. At fixed $R$ the average of a polynomial
over the translated kernel is a polynomial in the center with the
same highest homogeneous part. A uniform bound forces the polynomial
to be constant and letting $R\to\infty$ forces that constant to vanish.
Thus equalities of positive order derivatives of critical representatives
in $\cS_0'$ hold in the ordinary sense of distributions as well.

We explain the relation to Section~2.3 of the HAL manuscript of~\cite{Cur}.
In that construction a finite collection of pairs of Schwartz kernels gives
the reconstruction $\sum_j u*\lambda_j*\rho_j=u$ on Schwartz functions
in $L^a$, $1<a<\infty$, suppressing the sum over pairs. The subscripts
denote normalized dilates. Choose the moment order sufficiently high for
each smoothness under consideration, as in that section.

The adjoint sum $\sum_j w*\rho_j^**\lambda_j^*$ converges in Schwartz
seminorms for $w\in\cS_0$. At scales $2^{-j}\le1$, subtracting the value at
zero in the kernel variable gains $2^{-j}$ in every fixed seminorm. Indeed
the group law and the coefficients after differentiation are polynomial,
and the integrated factors have finite moments of every order. At large
scales expand the dilated convolution kernel in the input variable.
All polynomial terms vanish against $w$. The Taylor order can be taken
larger than the polynomial growth of any prescribed weight and differential
operator under dilation, giving summable decay. Pairing with Schwartz
functions identifies the sum with $w$. Thus this reconstruction can be
tested against tempered distributions.

For an integer $N>|\alpha|$, Taylor expansion using the moments of the finer factor
gives
$$
|\rho_j*\psi_l|+|\psi_j*\lambda_l|
\lesssim_N 2^{-N|j-l|}K_{\min(j,l)} .
$$
Here the finite moment order is chosen to kill the Taylor polynomial
through ordinary degree $N$, which is possible by taking homogeneous
degree at least $nN$. To see the bound, normalize the larger spatial
scale to one. In the finer convolution variable the displacement is
$\delta_{2^{-|j-l|}}y$. Each Taylor remainder of order $N$ gains
$2^{-N|j-l|}$ times a polynomial weight in $y$. The triangle inequality
moves the required weight in the output to the two Schwartz factors.
The same proof works in the reverse convolution order. Indeed, for a tempered distribution $u$ with finite-moment norm finite,
the adjoint reconstruction on tests gives
$$
\Delta_l u=\sum_j(u*\lambda_j)*(\rho_j*\psi_l) .
$$
After weighting by $2^{l\alpha}$ the bound at fixed $l-j$ has a
summable factor $2^{-(N-|\alpha|)|l-j|}$ by \eqref{eq:diag}.
This controls the spectral norm by the finite-moment norm on the
outputs, including distributional derivatives. For Schwartz inputs the second bound and spectral
reconstruction give the converse. Indeed the spectral sums converge
in $L^2$, so application of any fixed finite-moment kernel identifies
the sum with the desired convolution in distributions.
The finite family norms can be summed over the components. Taking a
smaller initial tolerance to absorb these two comparison constants
suffices to test the assertion of~\cite{Cur}.
The comparison uses the reproducing kernels and does not use the
approximation theorem in that manuscript.

\subsection{The dual estimate}

For $f,g,h_i\in\cS_0$ with $f=g+\sum_i X_i h_i$ set
$$
A=\|f\|_1,\quad B=\|g\|_{\calX_*^{-s}},\quad
H=\sum_i\|h_i\|_{\calX_*^{1-s}} .
$$
A sufficient estimate for \eqref{eq:ap} for each $\epsilon>0$ is
\begin{equation}\label{eq:dual}
\|f\|_{\calX_*^{-s}}\le C_\epsilon(A+B)+\epsilon H .
\end{equation}
For the Triebel--Lizorkin scale we will prove the stronger estimate
\begin{equation}\label{eq:strong}
\|f\|_{\F^{-s}_{r,1}}\le
C_\epsilon(A+\|g\|_{\F^{-s}_{r,\infty}})
+\epsilon\sum_i\|h_i\|_{\F^{1-s}_{r,\infty}} .
\end{equation}

For this last estimate take $u\in\F^s_{p,\infty}$ and extend the functional
$(f,g,(h_i))\mapsto\Pair u f$ by Hahn--Banach using the norm on the right.
Use $L^1$ for the first coordinate and embed the others by weighted analysis
in $L^r(c_0)$, with weights $2^{-js}$ and $2^{j(1-s)}$, respectively.
Schwartz tests with vanishing moments have the required vanishing tails.
The dual of $L^r(c_0)$ is $L^p(\ell^1)$, as is seen by restricting a
functional to finite coordinate sets, using the uniform bounds for the
partial sums of absolute values and passing to the limit by density.
Synthesis of these dual sequences therefore gives components $Y\in L^\infty$,
$V_0\in\F^s_{p,1}$ and $k$ functions in $\F^{s-1}_{p,1}$.
For the Besov estimate \eqref{eq:dual} the sequence spaces instead are
$\ell^t(L^r)$ with dual $\ell^q(L^p)$, including $t=1$.

Taking $f=g$ and all $h_i=0$ gives $u=Y+V_0$ in $\cS_0'$. Taking
$g=0$ and one $h_i$ arbitrary identifies the corresponding last component
as $-X_i V_0$. The extension bounds give \eqref{eq:mixed} after adjusting
the tolerance, or \eqref{eq:ap} in the Besov case. If one starts with \eqref{eq:dual} alone for the Triebel--Lizorkin
scale, take $L^r(\ell^t)$ for $t<\infty$ and $L^r(c_0)$ for $t=\infty$
on the test side. In both cases the dual sequences lie in $L^p(\ell^q)$,
by the same finite-coordinate argument. This gives \eqref{eq:ap} directly.
The sequence inclusions
$\ell^1\subseteq\ell^q\subseteq\ell^\infty$ give \eqref{eq:ap} from
\eqref{eq:mixed}.

Conversely, \eqref{eq:ap} implies \eqref{eq:dual}. For $u\in\cS_0$ write
$$
\Pair u f=\Pair Y f+\Pair{u-Y}g-\sum_i\Pair{X_i(u-Y)}{h_i}
$$
and use \eqref{eq:norm}. This necessity holds also for $h_i\in\calX_*^{1-s}$
with $f,g\in\cS_0$ and the divergence identity in $\cS_0'$. When $q<\infty$, approximate
$u-Y$ by tests in $\calX^s$. When $q=\infty$, approximate the $h_i$
instead in the dual scale with $t=1$. Their derivatives converge in
$\calX_*^{-s}$, and the pairings extend by reconstruction and H\"older.
This justifies the displayed identity in both cases.

For $q<\infty$, $S_N=\sum_{|j|\le N}\Delta_j^2$ converges strongly
on $\calX^s$ by bounded synthesis applied to the sequence tails.
It is a difference of two smooth low-pass multipliers obtained from
the same function by dilation. Its convolution kernel has uniformly
bounded $L^1$ norm. Each $S_NY$ is in $C_0(G)$ since $\Delta_jY\in L^p$
and $\psi_j$ is Schwartz. Starting at half the desired tolerance and
using continuity of differentiation after taking $S_NY$ proves the
assertion about $C_0(G)$.

\section{Nested partitions and concentration}\label{sec:grid}
\subsection{Equal volumes and the boundary estimate}

We need a boundary estimate conditional on all finer partitions. Random
cubes on doubling spaces are studied in~\cite{HK}. Here the polynomial
structure gives a direct construction with exactly equal volumes at each
level, including on groups without a lattice. The partitions only need
to exist on finite intervals of scales. The use of concentration in the
proof is related to the endpoint estimates of Stolyarov~\cite{Sto,An}.

Order exponential coordinates by layer and write $\lambda_i$ for the layer
of coordinate $i$. Fix a large integer $u_0$, set $D=2^{u_0}$ and fix
$a\in\{0,\ldots,u_0-1\}$. For $j\in J=[j_0,j_1]\cap\Z$ write
$l_j=a+u_0j$ and $\tau_j=2^{-l_j}$. At each level use the rectangular grid
of anchors of coordinate spacings $\tau_j^{\lambda_i}$ with independent
uniform offsets modulo those spacings. Make the choices independent across
levels. The ideal tile at an anchor is its left translate of
$$
\prod_i[-\tau_j^{\lambda_i}/2,\tau_j^{\lambda_i}/2).
$$
Use Haar measure normalized to agree with coordinate volume.
Each coordinate of the product of two elements is the sum of the corresponding
coordinates plus a polynomial in strictly lower layers. Thus the anchor of
the ideal tile containing a given point is determined by successive rounding.
Each ideal tile contains exactly $D^Q$ anchors of the next level. With the
lower coordinates fixed, the available interval in coordinate $i$ is half
open and has length $D^{\lambda_i}$ times the finer spacing.

At the finest level take the ideal tiles. Proceeding towards the coarsest
level, form each actual tile by collecting the child tiles whose anchors
are in its ideal tile. Write $\cD_j$ for the actual partition at level $j$
and $z_C$ for the anchor assigned to $C$. We have $|C|=\tau_j^Q$ and
$C\subset B(z_C,C_1\tau_j)$ by a geometric sum along ancestors, with
$C_1$ independent of $D\ge2$. If $j<j_1$, a point in the ideal tile at
distance greater than $C_1\tau_j/D$ from its complement belongs to the
actual tile. Indeed the anchor of its child tile then belongs to the ideal
tile. Taking $D$ large ensures $z_C\in C$.

A descendant $S$ at depth $L\ge1$ in $C\in\cD_j$ is interior if
$B(z_S,\tau\tau_j)\subset C$, where $\tau>0$ is small. Conditional on all
offsets from $j+1$ to $j_1$, a fixed such fine anchor has probability at most
\begin{equation}\label{eq:edge}
\eta=C_2(\tau+D^{-1})
\end{equation}
of being noninterior in its ancestor. To prove this, first take the ideal
tile containing the anchor. Its relative coordinates scaled to the unit box
are uniform there. In fact, given all lower coordinate offsets at level $j$,
the next relative coordinate is still a uniform remainder. A strip of
width $\delta$ along the boundary of the unit box has volume $O(\delta)$
for our distance. Multiplication by an element of size $\delta\le1$ moves
each coordinate in a fixed compact set by at most $C\delta$ by the polynomial
law. Outside the strip of width $\tau+C_1/D$, the entire required ball is
in the actual tile by the preceding inclusion. This tile contains $z_S$ and
so must be the ancestor of $S$. This proves \eqref{eq:edge} without any
assumption about independence among descendants.

\subsection{Testing a concentrated mass}

Let $\mathcal V$ be a finite-dimensional inner product space,
possibly the scalar field. For $f\in L^1(G,\mathcal V)$ set $A=\|f\|_1$, $v_C=\int_C f$, $a_C=|v_C|$ and
$$
d_C=\begin{cases}
\sum_{S\text{ child of }C}a_S-a_C&j<j_1,\\
\int_C|f|-a_C&j=j_1,
\end{cases}
\quad
e_C=\sum_{S\subseteq C}D^{-[C:S]}d_S+D^{-(j_1-j)}a_C ,
$$
where $[C:S]$ denotes the depth of $S$ in $C$. All sums over descendants
refer to this finite window. We have $d_C\ge0$, $\sum_C d_C\le A$ by
telescoping and $\sum_C e_C\le4A$ by geometric summation. At each available
depth $h$,
\begin{equation}\label{eq:mass}
\sum_{[C:S]=h}a_S=a_C+\sum_{[C:S]<h}d_S .
\end{equation}
For $0\le L\le j_1-j$ and any Lipschitz test $w:C\to\mathcal V$,
\begin{equation}\label{eq:lip}
\left|\int_C\Pair f w-\sum_{[C:S]=L}\Pair{v_S}{w(z_S)}\right|
\lesssim \tau_j\Lip_C(w)(D^{-L}a_C+e_C).
\end{equation}
Successive sums at depths $h,h+1$ differ by at most
$2C_1\tau_j D^{-h}\Lip_C(w)\sum_{[C:S]=h+1}a_S$. Sum over $h\ge L$
up to the penultimate depth using \eqref{eq:mass}. The last sum differs
from the integral by at most $2C_1\tau_{j_1}\Lip_C(w)\int_C|f|$.
Since $\int_C|f|=a_C+\sum_{S\subseteq C}d_S$, the last error is covered
by $e_C$.

For each parent at least $L$ levels above the finest partition, at each interior descendant anchor $z_S$ at depth $L$ choose tests $w$
on $C$ taking at $z_S$ the values of an orthonormal basis of $\mathcal V$.
Require $\|w\|_\infty\le C_0$ and
$\Lip_C(w)\le B_0/\tau_j$. For the translated smooth tests below the pairings
are measurable in the offsets. For definiteness retain just those interior
anchors satisfying the ideal boundary margin in the proof of \eqref{eq:edge}.
The same probability bound applies to all discarded positions. From now on
interior refers only to the retained descendants. Write $b_C$ for the maximum modulus of the integrals of
$f$ against these tests, zero for an empty list. Define
$$
\cA=\{C:b_C\ge\alpha a_C>0\},\quad
M_j^r=\sum_{C\in\cD_j}a_C^r,\quad T=\sum_{j\in J}M_j^r .
$$

Write $\mathcal N_t=\ell^t(J,L^t)$ for $1\le t<\infty$ and
$\mathcal N_\infty=\ell^\infty(J,L^r)$, with probability in the offsets.

\begin{lemma}\label{le:select}
Fix $1<r<\infty$, $1\le t\le\infty$ and $C_0$. One may choose $\alpha,\tau$ small, then $D$ large, and
finally $L$ large depending on $B_0$, so that
\begin{align}
\E T&\lesssim \E\sum_{C\in\cA}a_C^r+C_L A^r,\label{eq:t}\\
\|(M_j)\|_{\mathcal N_t}&\lesssim
\left\|\left(\left(\sum_{C\in\cD_j}b_C^r\right)^{1/r}\right)_j
\right\|_{\mathcal N_t}+C_L A .\label{eq:tm}
\end{align}
For Triebel--Lizorkin spaces we need only \eqref{eq:t} with $t=r$,
regardless of $q$. The constants on the leading terms are
independent of $B_0,L$ and the window.
\end{lemma}

\begin{proof}
For an interior $S$, some component of $v_S$ has modulus at least
$c_*a_S$ with $c_*=(\dim\mathcal V)^{-1/2}$. Test this component in
\eqref{eq:lip}. By \eqref{eq:mass} we get
$$
c_*a_S\le b_C+C_0(a_C+D^L e_C-a_S)+C B_0(D^{-L}a_C+e_C).
$$
If $C\notin\cA$ and $a_C>0$, choosing $\alpha$ and $B_0D^{-L}$ small
makes $a_S\le\theta a_C+C_L e_C$ for a fixed $\theta<1$ depending
only on $C_0$ and $\dim\mathcal V$. Cap each interior mass at $\theta a_C$, then reduce all
retained masses proportionally if their sum exceeds $a_C$. There are at
most $D^{LQ}$ masses, so the first operation loses at most $C_L e_C$,
and the second at most $D^L e_C$ by \eqref{eq:mass}. The remaining
$r$th power sum is at most $\theta^{r-1}a_C^r$. Using \eqref{eq:mass}
directly for selected or zero-mass parents gives in every case
$$
\left(\sum_{S\text{ interior}}a_S^r\right)^{1/r}
\le\gamma a_C+\ind_{\cA}(C)a_C+C_L e_C,\quad
\gamma=\theta^{1-1/r}<1 .
$$

Take the level $\ell^r$ norm, and then the norm $\mathcal N_v$
with $v=r$ or $t$. At level $j+L$ the ratio of the
noninterior $\ell^r$ norm to $M_{j+L}$ is at most one, with conditional
$r$th moment at most $\eta$ by \eqref{eq:edge}. Use zero for a zero
denominator. The denominator is fixed under the conditioning. The
noninterior part for finite $v$ thus costs at most
$\eta^{1/\max(r,v)}$ times the norm of $(M_j)$, by Jensen if $v<r$
and the bound by one if $v\ge r$. When $v=\infty$ take the $L^r$ norm
in the offsets at each level first. The cost is then $\eta^{1/r}$. Choose $\tau,D$ before $L$ so that this coefficient
plus $\gamma$ is strictly below one for both exponents. Absorb the two
terms. The coarsest $L$ levels cost at most $L^{1/v}A$, and the errors
are bounded by $C_L\sum_C e_C$ on each grid. For $v=r$ take the
$r$th power. For $v=t$ use $\ind_{\cA}(C)a_C\le b_C/\alpha$.
\end{proof}

\subsection{Recovery of the spectral pieces}

On $C\in\cD_j$ write $H_j=|C|^{-1/r}a_C$ and $W_j=|C|^{-1/r}e_C$.
We have
\begin{equation}\label{eq:rec}
2^{-l_j s}|\Delta_{l_j} f|\lesssim(H_j+W_j)*K_{l_j},\quad
\left\|\sum_{j\in J}2^{-l_j s}|\Delta_{l_j}f|\right\|_r
\lesssim T^{1/r}+A .
\end{equation}
Apply \eqref{eq:lip} componentwise at depth zero to
$w(y)=\overline{\psi_{l_j}(y^{-1}x)}$. Its supremum on $C$ and $\tau_j$ times
its Lipschitz constant are at most $C'K_{l_j}(z_C^{-1}x)$.
For the Lipschitz bound integrate the right-invariant derivatives of
the kernel along horizontal curves inside a fixed enlargement of the
ball containing $C$. The majorant is comparable for all choices of
$z_C$ in $C$. Use $\tau_j^s=|C|^{1/p}$ and sum.

For the second estimate $\sum_j\|W_j\|_r\le4A$. To treat $H_j$ set
$V_*=\sum_C|C|^{-1/r}d_C\ind_C$, so $\|V_*\|_r\le A$.
Multiplying \eqref{eq:mass} by $|C|^{1/p}D^{-hQ/p}$ and summing in
$h$ gives
$$
\sum_{S\subseteq C}|S|^{1/p}a_S
\lesssim |C|^{1/p}a_C+\int_C V_* .
$$
Write $h_C=|C|^{-1/r}a_C$. For any subfamily $\cI$ we have
\begin{equation}\label{eq:stack}
\left\|\sum_{C\in\cI}h_C\ind_C\right\|_r
\lesssim\left\|\sup_{C\in\cI}h_C\ind_C\right\|_r+A .
\end{equation}
For nonnegative $g\in L^p$ group the tiles in $\cI$ with $\av_C g>\lambda$
under their maximal members. Their union lies in $\{\cM g>c\lambda\}$
by the diameter and volume bounds. Apply the last estimate on each
maximal member and integrate in $\lambda$. This gives
$$
\sum_{C\in\cI}|C|^{1/p}a_C\av_C g
\lesssim\int\left(\sup_{C\in\cI}h_C\ind_C+V_*\right)\cM g .
$$
By H\"older, the maximal theorem and duality this proves \eqref{eq:stack}.
For the whole family $\|\sup_j H_j\|_r\le T^{1/r}$. Using
\eqref{eq:diag} now proves \eqref{eq:rec}.

\section{Approximation above and at the critical index}\label{sec:pos}
\subsection{Cutoffs from the filtration}

Assume $p\ge m$. Choose a homogeneous basis $(E_i)$ adapted to all $I_h$,
with the given basis of $W$ in the first layer. For each $i$ write
$\beta_i=\max\{h:E_i\in I_h\}$, so $\sum_i\beta_i=m$ and
$0\le\beta_i\le\lambda_i$. At least one horizontal field $Y_0$ has weight
zero. Denote its coordinate by $y$. In exponential coordinates $x_i$ set
$u_i=x_i/R^{\beta_i}$, $R\ge1$. The coefficients of $E_i$ in the $u$
variables and their derivatives of any fixed order on compact sets are
$O(R^{-\beta_i})$. Indeed each term in the product formula contributing
to a coordinate of weight $\beta_l$ is a bracket whose input weights sum
to at most $\beta_l$, by \eqref{eq:fil}. Differentiate the product in the
second argument along $E_i$ at zero. One input has weight $\beta_i$ and
the remaining factors contribute at most $R^{\beta_l-\beta_i}$ before
the output is divided by $R^{\beta_l}$. This only uses the filtration.

Let $u_+,u_0'$ denote the positive and zero weight variables. Choose
$M>4Q+2n+2s+10$ an integer and define
$$
U_R(x)=\phi(u_+)\zeta(u_0'),\quad \Psi_R=Y_0^M U_R ,
$$
where both factors are smooth and compactly supported, $\phi=1$ near zero
and $\zeta=y^M/M!$ there. Then $\Psi_R(1_G)=1$ and all fixed horizontal
derivatives of $\Psi_R$, including order zero, are uniformly bounded.
For $X$ one of the $X_i$ and $P$ any horizontal differential word,
\begin{equation}\label{eq:cut}
|P X\Psi_R|+\sum_{h=0}^{n-1}|(\ad_{Y_0}^h X) U_R|\lesssim_P R^{-1}.
\end{equation}
These functions vanish outside a set of the form
\begin{equation}\label{eq:shell}
|u_0'|\le C,\quad cR\le\max_{\beta_i>0}|x_i|^{1/\beta_i}\le CR .
\end{equation}
Indeed, where $\phi$ is identically one, the function $U_R$ is locally
a lift from the quotient by $\exp I_1$. The zero weight coordinates are
precisely the coordinates on that quotient. Left-invariant derivatives
preserve lifts, and fields in $I_1$ annihilate them. Elsewhere the
coefficient bounds give \eqref{eq:cut}. The commutator identity
\begin{equation}\label{eq:primitive}
X\Psi_R=\sum_{h=0}^{n-1}Y_0^{M-h}G_{R,h},\quad
G_{R,h}=(-1)^h\binom{M}{h}(\ad_{Y_0}^h X)U_R
\end{equation}
follows by commuting $X$ through the $M$ factors and using nilpotence.

Choose a large integer $b$. For $p>m$ take the terms at $R=2^b$.
For $p=m$ take the arithmetic mean over $R=2^i$, $0\le i<b$.
Use $\Psi,G_h$ for the resulting functions. The shells \eqref{eq:shell}
have bounded overlap and volume at most $CR^m$, so
\begin{equation}\label{eq:small}
\|P X\Psi\|_p+\sum_h\|G_h\|_p\lesssim_P \eta_b,\quad
\eta_b=\begin{cases}2^{-b(1-m/p)}&p>m,\\ b^{-1/r}&p=m.\end{cases}
\end{equation}
In both cases $\Psi$ has value one at the identity, uniformly bounded
supremum and Lipschitz constant, and support in a ball of radius $C2^b$.
The last assertion follows from $\beta_i\le\lambda_i$.

\subsection{One level of tests}

With the supremum bound just obtained choose $\alpha,\tau,D$ as in
Lemma~\ref{le:select}. At an interior descendant anchor $z$ of a level
$j$ tile take the test
$$
\Psi\left(\delta_{\rho_j^{-1}}(z^{-1}x)\right),\quad
\rho_j=2^{-j_*},\quad j_*=l_j+b+c_0 .
$$
Choose the fixed integer $c_0$ large enough that the entire rescaled
support, including the sets in \eqref{eq:shell}, lies inside the parent.
The Lipschitz parameter $B_0$ is $O(2^{b+c_0})$. Choose $L$ only now.

Select one maximizing test $\psi_C$ on each tile with tests, breaking
ties by the order of the anchors. For any finitely supported coefficients
$\mu_C$, zero on tiles without tests, write
$$
U_j=\sum_{C\in\cD_j}\mu_C\psi_C,\quad
u_j=\left(\sum_{C\in\cD_j}|\mu_C|^p\right)^{1/p}.
$$
Write $XU_j=\sum_h Y_0^{M-h}G_{j,h}$ using \eqref{eq:primitive}.
Here $G_{j,h}$ is the corresponding sum with $\Psi$ replaced by $G_h$
and multiplied by $\rho_j^{M-h-1}$. With $v=s-1$ set
$$
B_j=\rho_j^{2M-v}|\cL^M XU_j|
+\sum_{h=0}^{n-1}\rho_j^{-v-M+h}|G_{j,h}|,\quad
B_j^0=\rho_j^{2M-s}|\cL^M U_j|+\rho_j^{-s}|U_j|.
$$
Each term has net scaling factor $\rho_j^{-s}$. Disjointness at each
level, $s=Q/p$ and \eqref{eq:small} give
$\|B_j\|_p\lesssim\eta_b u_j$ and $\|B_j^0\|_p\le C_b u_j$.
Moreover for a fixed $c>0$,
\begin{align}
2^{lv}|\Delta_l XU_j|&\lesssim2^{-c|l-j_*|}B_j*K_l,\label{eq:freq}\\
2^{ls}|\Delta_l U_j|&\lesssim2^{-c|l-j_*|}B_j^0*K_l.\label{eq:freqzero}
\end{align}
For $l\ge j_*$ move $\cL^M$ onto the input, replacing the annular
multiplier by $b_0(\lambda)\lambda^{-2M}$ and extracting $2^{-2Ml}$.
This gives $(2^l\rho_j)^{v-2M}$ or $(2^l\rho_j)^{s-2M}$. For $l<j_*$
move $Y_0^{M-h}$ onto the kernel in \eqref{eq:freq}. The right-invariant
derivative is bounded by $C2^{l(M-h)}K_l$, giving
$(2^l\rho_j)^{v+M-h}$. The exponent is positive even for $s<1$.
In \eqref{eq:freqzero} the kernel bound alone gives $(2^l\rho_j)^s$.

Here and below, a pairing of a compactly supported smooth test
with a function in $\cS_0$ can be computed by reconstructing the
latter in the Schwartz topology. For the Besov estimate take the supremum over $u_j\le1$ in the pairing
of $U_j$ with $f=g+\sum_i X_i h_i$. Reconstruction with $\Delta_l^2$
and \eqref{eq:freq}--\eqref{eq:freqzero} give
$$
\left(\sum_{C\in\cD_j} b_C^r\right)^{1/r}
\lesssim\sum_l 2^{-c|l-j_*|}
\left(C_b2^{-ls}\|\Delta_l g\|_r+
\eta_b\sum_i 2^{-lv}\|\Delta_l h_i\|_r\right).
$$
The bound is independent of the offsets. Since the $j_*$ are distinct,
discrete Young and \eqref{eq:tm} bound the joint norm of $M_j$ by
$C_L A+C_b B+C\eta_b H$. Apply the first estimate in \eqref{eq:rec}
and $\sum_j\|W_j\|_r\le4A$. Sum over the fixed number of residues $a$
and increase the windows. This proves \eqref{eq:dual} by taking $b$
large, since the coefficient of $\eta_b H$ is independent of $L,b$.

\subsection{Overlaps in a missing direction}

Suppose $|\mu_C|\le a_C^{r-1}$. We prove
\begin{equation}\label{eq:sumB}
\left\|\sum_j B_j\right\|_p\lesssim\eta_b(T+A^r)^{1/p},\quad
\left\|\sum_j B_j^0\right\|_p\le C_b(T+A^r)^{1/p}.
\end{equation}
We work before convolution to retain the support restriction in the
coordinate $y$. For $C\in\cD_j$ let $E_{C,i}$ be the image of
\eqref{eq:shell} for $R=2^i$ under the dilation by $\rho_j$ and
left translation used for $\psi_C$. Set $V_{j,i}=\rho_j^Q 2^{mi}$.
Since $y$ is a homomorphism to $\R$, for every interval $I\subset\R$,
$$
|E_{C,i}|\lesssim V_{j,i},\quad
|E_{C,i}\cap y^{-1}(I)|\lesssim V_{j,i}|I|/\rho_j .
$$
Indeed before the dilation the other coordinates lie in a box of volume
$O(2^{mi})$ and the interval has length $|I|/\rho_j$. The projection of
a shell of a descendant $S$ at depth $h$ lies in an interval of length
$O(\rho_{j+h})$. Consequently
\begin{equation}\label{eq:overlap}
|E_{C,i}\cap E_{S,l}|\lesssim\min\{V_{j+h,l},D^{-h}V_{j,i}\}.
\end{equation}

When $p=m$, \eqref{eq:cut} gives
$$
B_j\lesssim b^{-1}\sum_{C\in\cD_j}a_C^{r-1}
\sum_{0\le i<b} V_{j,i}^{-1/p}\ind_{E_{C,i}} .
$$
Indeed $\rho_j^{-s}2^{-i}=V_{j,i}^{-1/p}$. Since tiles are disjoint and
each test uses the same center for all its shells, the sum has bounded
overlap uniformly in $b$. In $B_{j+h}^{p-1}$ we can thus take the power
term by term up to a fixed constant. The resulting coefficient at $S$
contains $a_S$, since $(r-1)(p-1)=1$. For fixed $i$ write
$x_l=V_{j+h,l}/V_{j,i}$. Then
\begin{align*}
\sum_l V_{j,i}^{-1/p}V_{j+h,l}^{-1/r}|E_{C,i}\cap E_{S,l}|
&\lesssim\sum_l\min\{x_l^{1/p},D^{-h}x_l^{-1/r}\}\\
&\lesssim D^{-h/p}.
\end{align*}
The two geometric sums meet at $x_l=D^{-h}$ and $x_{l+1}/x_l=2^m$.
Summing in $i$ costs at most $b$. Only descendants can intersect the
parent support. It follows that
\begin{align}
\sum_j\int B_j B_{j+h}^{p-1}
&\lesssim b^{1-p}D^{-h/p}
\sum_{j,C\in\cD_j}a_C^{r-1}\sum_{[C:S]=h}a_S\nonumber\\
&\lesssim\eta_b^p D^{-h/p}(T+hA^r).\label{eq:cross}
\end{align}
Here $j,j+h\in J$ and $h\ge0$. For the last bound use \eqref{eq:mass}
and $a_C\le A$. Each increment occurs at most $h$ times.

When $p>m$, only $i=b$ occurs and $\rho_j^{-s}2^{-b}=\eta_b V_{j,b}^{-1/p}$.
Using the finer volume alone gives \eqref{eq:cross} with $D^{-hQ/p}$
in place of $D^{-h/p}$. For $B_j^0$ the pointwise bound on $C$ is
$C_b|C|^{-1/p}a_C^{r-1}$. Using the finer tile volume gives the same
estimate with $C_b$ in place of $\eta_b^p$.

For any finite nonnegative sequence $(F_j)$,
$$
\left(\sum_j F_j\right)^p\le p\sum_j F_j
\left(\sum_{h\ge0}F_{j+h}\right)^{p-1}
\le p\sum_j\sum_{h\ge0} w_h F_j F_{j+h}^{p-1}.
$$
The first inequality telescopes the powers of the tails. For $1<p\le2$
use subadditivity and $w_h=1$. For $p>2$ use Jensen with probability
weights $\lambda_h=c(1+h)^{-2}$ and $w_h=\lambda_h^{2-p}$.
Summing \eqref{eq:cross} with these weights proves \eqref{eq:sumB}.

\subsection{Completion of the sufficient estimate}

Let $U=\sum_j U_j$. Sum \eqref{eq:freq} and \eqref{eq:freqzero}
over $l,j$, grouping by the difference $l-j_*$. For each fixed difference
apply \eqref{eq:diag} and then sum the geometric factors. By \eqref{eq:sumB},
$$
\|XU\|_{\F^v_{p,1}}\lesssim\eta_b(T+A^r)^{1/p},\quad
\|U\|_{\F^s_{p,1}}\le C_b(T+A^r)^{1/p}.
$$
On a finite subfamily of $\cA$ take $|\mu_C|=a_C^{r-1}$ with phases
making the pairings nonnegative. Set all other coefficients to zero.
Write $B_\infty,H_\infty$ for the norms on the right of \eqref{eq:strong}.
By reconstruction against $f=g+\sum_i X_i h_i$,
$$
\alpha\sum_{C\text{ chosen}}a_C^r\le |\Pair f U|
\le (C_b B_\infty+C\eta_b H_\infty)(T+A^r)^{1/p}.
$$
The pairing is legitimate for these compact smooth tests. In particular
their low frequency tails at the indicated orders are summable by
\eqref{eq:freq} and \eqref{eq:freqzero}. Take the supremum over finite
subfamilies and apply \eqref{eq:t}. With $T_*=\E T+A^r$ this yields
$$
T_*\le C_L A^r+(C_b B_\infty+C\eta_b H_\infty)T_*^{1/p}.
$$
Young's inequality bounds $T_*^{1/r}$ by
$C_L' A+C_b' B_\infty+C'\eta_b H_\infty$.
By \eqref{eq:rec} the deterministic norm of the sum over this residue
and window satisfies the same bound up to a fixed constant. Sum over
residues, choose $b$ so that the coefficient of $H_\infty$ is below
$\epsilon$, and exhaust the levels by monotone convergence. This gives
\eqref{eq:strong} and proves sufficiency.

\subsection{Continuity at the infinite fine index}

For $u\in\F^s_{p,1}$ we can take $Y\in C_0$ in \eqref{eq:mixed} while
keeping $M_u=\|u\|_{\F^s_{p,\infty}}$ on the right. Indeed take half
the tolerance first. Then $Y=u-V_0\in\F^s_{p,1}$, so we can replace it
by $S_NY$ as in Section~\ref{sec:analytic}, choosing $N$ so that
$
\|(I-S_N)Y\|_{\F^s_{p,1}}+
\sum_i\|X_i(I-S_N)Y\|_{\F^{s-1}_{p,1}}\le \epsilon M_u/2 .
$
We may assume $M_u>0$ since otherwise the zero representative suffices.
No uniform bound on $N$ is needed.

For general $u\in\F^s_{p,\infty}$ write $A_l=2^{ls}\Delta_l u$ and
$$
C_l(x)=\begin{cases}
A_l(x)\ind_{\{|A_l(x)|\le2^{ls/2}M_u\}}&l\ge0,\\
A_l(x)\ind_{\{|x|\le2^{-l/2}\}}&l<0.
\end{cases}
$$
The synthesis $Z=\sum_l2^{-ls}\Delta_l C_l$ is in $C_0$ with
$\|Z\|_\infty\lesssim M_u$. In fact each term is in $C_0$ and the
supremum bounds are $C2^{-ls/2}M_u$ for $l\ge0$ by the kernel $L^1$
bound and $C2^{lQ/(2r)}M_u$ for $l<0$ by the kernel supremum bound and
$\|C_l\|_1\lesssim 2^{-lQ/(2r)}M_u$.

The sequence $(A_l-C_l)$ belongs to $L^p(c_0)$. Almost everywhere it
vanishes eventually at both ends, and its supremum is bounded by
$\sup_l|A_l|$. Split the indices into successive finite blocks in $|l|$
with the norm of the remaining tail at most $2^{-j}M_u$ after block $j$.
By bounded synthesis the blocks give functions $u_j$ satisfying
$$
u=Z+\sum_j u_j,\quad u_j\in\F^s_{p,1},\quad
\sum_j\|u_j\|_{\F^s_{p,\infty}}\le C_*M_u .
$$
Apply the preceding finite-index argument to each $u_j$ with tolerance
$\epsilon/C_*$. Add the continuous parts to $Z$ by uniform convergence
and sum the remainders in $\F^s_{p,1}$. This proves \eqref{eq:mixed}
with $Y\in C_0$ without assuming norm density at $q=\infty$.

For comparison take a selected field $X\ne0$ and a real nonzero
$\psi\in\cS_0$. Then $\varphi=X\psi\ne0$, since the orbits of $X$
are unbounded. For a large fixed integer $L$ define
$$
u=\sum_{n\ge1}\psi\circ\delta_{2^{nL}},\quad
\varphi_j=2^{j(Q-1)}\varphi\circ\delta_{2^j}.
$$
The series converges in $L^p$ and
$2^{ls}\|\Delta_l u\|_p\le\sum_{n\ge1}2^{(l-nL)s}
\|\Delta_{l-nL}\psi\|_p\le\|\psi\|_{\B^s_{p,1}}$.
Also $\|\varphi_j\|_{\B^{1-s}_{r,1}}=\|\varphi\|_{\B^{1-s}_{r,1}}$.
For $j$ a positive multiple of $L$,
$$
\Pair{Xu}{\varphi_j}
=\sum_{n\ge1}2^{nL-j}\int(X\psi)(\delta_{2^{nL-j}}x)\varphi(x)\,dx .
$$
The term with $nL=j$ equals $\|\varphi\|_2^2$. For $a=nL-j<0$ the
absolute bound is $C2^a$, and for $a>0$ it is $C2^{-(Q-1)a}$ by
change of variables. Since $Q\ge2$, choosing $L$ large makes the sum
at least $\|\varphi\|_2^2/2$ uniformly in $j$. For any bounded $Y$
continuous at the identity,
$$
\Pair{XY}{\varphi_j}=-\int Y(\delta_{2^{-j}}x)X\varphi(x)\,dx\longrightarrow0
$$
by dominated convergence. Pairing against $\varphi_j$ therefore bounds
$\|X(u-Y)\|_{\B^{s-1}_{p,\infty}}$ from below by a fixed positive constant.
This gives the asserted distinction between the two scales.

\section{A divergence obstruction}\label{sec:neg}
\subsection{Truncated point masses}

A distribution has dyadic degree $d$ if pullback by $\delta_2$
multiplies it by $2^d$.

\begin{lemma}\label{le:failure}
Suppose a tempered vector distribution $H$ has dyadic degree $1-Q$ and
\begin{equation}\label{eq:fund}
\sum_i X_i H_i=\delta_{1_G}.
\end{equation}
Suppose also that for each Schwartz function $\psi$, $L=H*\psi$ satisfies
\begin{equation}\label{eq:integrability}
L\in L^{r_0}\cap L^{r_1},\quad (1+|x|)^\gamma L\in L^r
\end{equation}
for some $1<r_0<r<r_1<\infty$ and $\gamma>0$. Then $W$ does not admit
approximation.
\end{lemma}

\begin{proof}
Let $\chi$ be the kernel of a compact smooth spectral cutoff equal
to one near zero for $\sqrt{\cL}$, and
$\chi_j=2^{jQ}\chi\circ\delta_{2^j}$. Its integral is one.
Set $f_N=\chi_N-\chi_0$ and $h_N=f_N*H$.
The difference kernel has all moments zero since the multiplier
is supported away from zero. All convolutions with $H$ used here
are defined by transposition against Schwartz functions. Associativity
with a Schwartz factor on either side follows by integrating the two
test factors first. Their convolution converges in Schwartz seminorms
because the group law and its inverse are polynomial. We have
$f_N=\sum X_i h_{i,N}$ and $\|f_N\|_1\lesssim1$.
On the $N-O(1)$ intermediate levels $\Delta_j f_N=\psi_j$
by the spectral calculus. Hence
\begin{equation}\label{eq:point}
\|f_N\|_{\calX_*^{-s}}\gtrsim N^{1/v},\quad
v=\begin{cases}r&\text{in the Triebel--Lizorkin case},\\
t&\text{in the Besov case}.
\end{cases}
\end{equation}
For the first bound take an annulus of radii ratio less than two where
$\psi$ has positive $L^r$ mass, and use the corresponding single
term on each disjoint dilate of this annulus.

We show $\|h_N\|_{\calX_*^{1-s}}\lesssim (N+1)^{1/v}$.
By dyadic homogeneity and associativity with Schwartz factors,
$$
2^{j(1-s)}\Delta_j h_N=f_N*L^{(j)},\quad
L^{(j)}=2^{jQ/r}L\circ\delta_{2^j},\quad L=H*\psi .
$$
For $0\le j\le N$ the Besov bound follows at once.
For the Triebel--Lizorkin bound first sum the absolute values of
$L^{(j)}$, then convolve with $|f_N|$. The $L^r$ norms of $L$ on
successive dyadic annuli form an $\ell^1$ sequence by \eqref{eq:integrability},
using $r_1$ at zero and the power weight at infinity. The $L^r$
norms of the sum on the annuli are bounded by the discrete convolution
of this sequence with the reflected indicator of $[0,N]$. Young's
inequality gives $C(N+1)^{1/r}$.

For $j>N$, Young's inequality with $1+1/r=1/r_0+1/u$ gives
$$
\|f_N*L^{(j)}\|_r
\lesssim 2^{-(j-N)Q(1/r_0-1/r)}.
$$
For $j<0$ use the zero integral of $f_N$ and
\begin{equation}\label{eq:shift}
\|L(y^{-1}\,\cdot\,)-L\|_r\lesssim |y|^\beta
\end{equation}
for some $\beta>0$. To verify \eqref{eq:shift} for $|y|\le1$,
the part $|x|>R\ge2$ costs $O(R^{-\gamma})$ by the weight.
On the remaining ball differentiate $L(\exp(-t\log y)x)$ in $t$.
The coefficients in the left-invariant frame are those of
$-\operatorname{Ad}_{x^{-1}}\log y$. By the bracket expansion and the layer
degrees, they are at most $C|y|R^{n-1}$. All left-invariant basis
derivatives of $L$ belong to $L^r$ by \eqref{eq:integrability} with
derivatives of $\psi$. Thus the inner region costs $O(|y|R^{n-1})$ by
translation invariance. Take $R=2|y|^{-1/(2n)}$. For larger $y$ the
triangle inequality suffices. After rescaling, integration against
$|f_N|$ gives $O(2^{j\beta})$ since the $\beta$-moments of $|f_N|$
are uniformly bounded.

With $g=0$, \eqref{eq:dual} would now give
$c N^{1/v}\le C C_\epsilon+C'\epsilon(N+1)^{1/v}$.
Here $v$ is finite in both cases. Taking $\epsilon$ small and then
$N$ large gives a contradiction.
\end{proof}

\subsection{Localized kernels on the subgroup}

Write $k'\in K$ in exponential coordinates $(w,b)$, $w\in W$ and
$b\in\bigoplus_{j\ge2}\kk_j$. In the subgroup and central kernel arguments let $d_0=Q_K$.
Given an open cone $\Gamma$ about a unit vector of $W$, there is a
locally integrable vector field $H_K$ on $K$, smooth off the identity,
of dyadic degree $1-d_0$, with horizontal divergence $\delta_{1_G}$ on
$K$. Away from the identity its support lies where $w\in\Gamma$ and
$|k'|_K\lesssim|w|$, and
\begin{equation}\label{eq:cone}
|H_K(k')|\lesssim |k'|_K^{1-d_0},\quad
\int|H_K(w,b)|\,db\lesssim |w|^{1-k}.
\end{equation}
Here $k=\dim W$ and $|\,\cdot\,|_K$ is a homogeneous norm on $K$.

Choose a smooth bump $\phi$ of integral one supported where $|w|\sim1$
in the cone and let $\phi_j=2^{jd_0}\phi\circ\delta_{2^j}$. We first
solve $\sum_i X_i V_i=\phi_1-\phi_0$ with smooth compact support inside
the cone away from $w=0$. Take the bump in a small ball so that both
supports can be joined along dilations in this open set. In exponential
coordinates cover them and a joining path by finitely many boxes with
connected overlap graph. Use a partition of unity, then pass integrals
along a spanning tree using unit mass bumps on the overlaps. This splits
the right side into zero-integral functions supported in individual boxes.
For each such function subtract its first coordinate integral times a
unit integral bump in that coordinate. The difference has a compactly
supported first primitive. Apply the same operation to the remaining
integral in the other coordinates. This solves the ordinary divergence
problem. Expand that vector field in a full left-invariant frame on $K$.
Every frame field has zero divergence for Haar measure, so the divergence
is the sum of the fields applied to their coefficients. Each higher layer
field is a linear combination of brackets of the $X_i$. Expanding the
brackets and grouping by the leftmost letter gives the required horizontal
divergence without enlarging the support.

Define
$$
H_K=\sum_{j\in\Z}2^{j(d_0-1)} V\circ\delta_{2^j}.
$$
At $w\ne0$ only boundedly many terms occur, and their size is $O(|w|^{1-d_0})$
on $|k'|_K\lesssim|w|$. The allowed $b$ volume is $O(|w|^{d_0-k})$,
proving \eqref{eq:cone} and local integrability. The divergence telescopes
to the point mass by distributional convergence. This also works for
$d_0=1$ on either half-line.

\subsection{The necessary subgroup bound}

For $p<d_0$ push $H_K$ forward under the inclusion $K\to G$. This gives
\eqref{eq:fund} and the ambient degree $1-Q$. Choose a graded vector
space complement to $\kk$ and write $g=k_0\exp S$ with $k_0\in K$
and $S$ in the complement. The coordinate map and its inverse are
triangular polynomials and Haar measure is a product up to normalization.
By homogeneity and compactness
$|k'^{-1}g|\sim |k'^{-1}k_0|_K+|S|$.
For every Schwartz function $\psi$ this gives
$$
|H*\psi(g)|\lesssim_N(1+|k_0|_K)^{1-d_0}(1+|S|)^{-N}.
$$
For $|k_0|_K\ge2$ integrate first over $|k'|_K\le c|k_0|_K$ with
$c$ small, using rapid decay of the kernel and the bound $O(|k_0|_K)$
for the mass there. On the complement use the pointwise bound for $H_K$
and integrability of the translated Schwartz majorant. For bounded $k_0$
use local integrability and rapid decay. As $(d_0-1)r>d_0$,
\eqref{eq:integrability} follows with room in the exponents.
Lemma~\ref{le:failure} proves the necessary bound without normality.

\subsection{The partial dilation and an integer-order test}

In Section~3.2 of the public version of~\cite{Cur} the map $S_\sigma$ contracts
the first $k$ horizontal coordinates by $2^{-\sigma}$ while fixing
the other coordinates. Proposition~3.1 there uses a uniform bound
for the change in the norm of $S_\sigma x$ under multiplication
of $x$ by an element of bounded homogeneous norm.
Take exponential coordinates on $\HH^1$
and set $k=1$, $x=(2^\sigma,0,0)$ and $y=(0,1,0)$.
Then $|S_\sigma x|$ and $|y|$ are bounded, but
$$
S_\sigma(xy)=(1,1,2^{\sigma-1}),\quad
|S_\sigma(xy)|\sim2^{\sigma/2}.
$$
The same calculation works with the homogeneous norm in that
manuscript. The central component in \cite[Proposition~3.6]{WY}
is instead scaled by $2^{-2\sigma}$. The two dilation rules have
different effects on the group product.

We give a direct obstruction to the stated range, independent of the
angular construction. Take $\HH^2$ with $Q=6$, the noncommuting pair
$X,Y$ belonging to the first copy $K=\HH^1$, and $p=3$, $q=2$,
$s=2$. Thus $k=2<\min(3,4)$. For a nonnegative smooth bump $\phi$
of integral one on an annulus in $K$, invariant under negating its
horizontal variables, write $\phi_j(w)=2^{4j}\phi(\delta_{2^j}w)$.
We prove for smooth $v$ that
\begin{equation}\label{eq:trace}
\left|\int_K(\phi_N-\phi_0)v\right|
\lesssim N^{2/3}
\left(\|\nabla_H Xv\|_3+\|\nabla_H Yv\|_3\right),
\end{equation}
where $N\ge1$ is an integer and $\nabla_H$ is the full horizontal gradient on $\HH^2$.

The construction in the preceding subsection using overlapping
boxes gives a horizontal divergence for any smooth function of integral
zero compactly supported in a connected open set, with support
preserved inside that open set. We use it first on $K$ and then
on the ambient group.

In a slightly larger connected annulus in $K$, write
$\phi_1-\phi_0=XW_1+YW_2$ by this observation.
The two vanishing horizontal first moments imply $\int W_i=0$
by integration by parts. For either $W_i$ and any smooth $B$,
\begin{equation}\label{eq:subtrace}
\left|\int_K W_i(w) B(w)\,dw\right|
\le C\|\nabla_H B\|_{L^3(\mathcal A)}
\end{equation}
on a fixed ambient annulus $\mathcal A$. Indeed write points as
$w\exp z$ with $z$ in the second horizontal plane. Replace $B(w)$
by its average against a smooth probability bump in a small ball
of that plane. The difference is bounded after integration by a
constant times the integral of $|\nabla_H B(w\exp z)|/|z|$ over a
fixed bounded region away from the origin, by integration along
the horizontal radii $w\exp(tz)$. This costs at most the right side
of \eqref{eq:subtrace} since $|z|^{-1}$ is locally in $L^{3/2}$
in dimension two. The averaged term uses a smooth ambient test of
integral zero supported in the annulus. Apply the horizontal
divergence observation again and integrate by parts.

Apply \eqref{eq:subtrace} to $Xv,Yv$ and rescale to each successive
annulus. The factor $2^{-2j}$ from the two derivatives cancels the
volume factor $2^{6j/3}$. Summing by H\"older over boundedly overlapping
annuli proves \eqref{eq:trace}.

Take $u_N=\sum_{j=1}^N \theta\circ\delta_{2^j}$ with $\theta$ a smooth
compactly supported cutoff equal to one near zero. Its horizontal
second derivatives have $L^3$ norm $O(N^{1/3})$ by bounded overlap of their supports. In particular,
$\|\cL u_N\|_3\lesssim N^{1/3}$, so by~\cite[Proposition~8.3]{HRRV}, $\|u_N\|_{\F^2_{3,2}}\lesssim N^{1/3}$. The trace pairing in
\eqref{eq:trace} on $u_N$ is $N+O(1)$. If an approximant $B_N$ as
in \eqref{eq:ap} existed, apply \eqref{eq:trace} to a smooth
left mollification of $u_N-B_N$. This commutes with the left-invariant
derivatives, and the first-order error norms bound the two terms on
the right up to a fixed factor. A possible polynomial in the
second derivatives vanishes since $u_N-B_N$ is bounded and the
$L^3$ representatives pair to zero against large-scale normalized
averages. Send the mollifier radius to zero for $u_N$, bounding the
other trace by $2\|B_N\|_\infty$. We would obtain
$$
N-O(1)-C_\epsilon N^{1/3}\lesssim\epsilon N ,
$$
an impossibility for small fixed $\epsilon$. This test does not
require any pointwise trace for $B_N$.

\section{The additional central directions}\label{sec:extra}
\subsection{A transverse line for each sector}

Assume \eqref{eq:central} and use the decomposition
$[W,V]=\kk_2\oplus E$ from the introduction. Let $e=\dim E>0$, so
$m=d_0+e$. We construct a kernel satisfying Lemma~\ref{le:failure}
whenever $p<m$. The construction does not require a single $w\in W$
for which $[w,V]$ projects onto $E$. For instance in a free two-step
algebra, if $U$ is a complement to $W$ in $V$, then
$E$ can be identified with $W\otimes U$. A fixed $w$ gives rank at
most $\dim U$, whereas $e=k\dim U$.

Fix a horizontal complement $U$ and write $[w,v]_E$ for the projection
of $[w,v]$ onto $E$. For every unit $\tau\in E^*$ we can find unit
$w\in W$, $v\in U$ such that $\Pair{\tau}{[w,v]_E}>0$. Otherwise $\tau$
would vanish on a spanning set of $E$. By compactness choose a finite
smooth partition of unity $\chi_\ell$ on the sphere in $E^*$, extended
with degree zero, unit vectors $v_\ell\in U$ and open cones
$\Gamma_\ell$ in $W$ such that
\begin{equation}\label{eq:sector}
\Pair{\tau}{[w,v_\ell]_E}\ge c|\tau||w|
\quad(\tau\in\supp\chi_\ell,\ w\in\Gamma_\ell).
\end{equation}
For $\sigma\in\{1,-1\}$ take a subgroup kernel $H_{K,\ell,\sigma}$
as in \eqref{eq:cone} supported in the cone $\sigma\Gamma_\ell$.

Fix $\ell$ and write $v=v_\ell$. Choose a graded complement $\mathfrak s$
so that $\g=\R v\oplus\mathfrak s\oplus\kk\oplus E$. Use coordinates
\begin{equation}\label{eq:coord}
F_\ell(a,S,k_0,z)=A(a,S)k_0\exp z,\quad
A(a,S)=\exp(av)\exp S .
\end{equation}
Here $a\in\R$, $S\in\mathfrak s$, $k_0\in K$, $z\in E$.
For $S$ we use its homogeneous size. For $z,Z\in E$ and
$\tau,\omega\in E^*$ we use Euclidean norms.
The map and its inverse are triangular homogeneous polynomials with
constant nonzero Jacobians. We fix the same measures on $K,E$ for all
$\ell$. Define $H_{\ell,\sigma}$ by pushing forward the tensor product
\begin{equation}\label{eq:mult}
H_{K,\ell,\sigma}(k_0)\,\delta_0(S)\,
\mathcal F^{-1}_{\xi,\tau\to a,z}
[\ind_{\{\sigma\xi>0\}}\chi_\ell(\tau)]
\end{equation}
under $F_\ell$. Use $e^{-i(a\xi+\Pair{\tau}{z})}$ in the forward
transform and Lebesgue measure with the corresponding inverse factors.
The bounded multiplier defines a tempered distribution regardless of its
values on the axes. The pushforward has dyadic degree $1-Q$ since its
transverse factor has degree $-(Q-d_0)$.

Right multiplication by $\exp(tX_i)$ changes only $k_0$ because $E$ is
central. Taking divergence in \eqref{eq:mult} replaces the subgroup kernel
by a point mass. Summing both signs now gives the pushforward of
$\mathcal F^{-1}\chi_\ell$ by $z\mapsto\exp z$. Only at this stage do
we sum over $\ell$, on the common central subspace. Thus
$H=\sum_{\ell,\sigma}H_{\ell,\sigma}$ satisfies \eqref{eq:fund}.
If real distributions are desired, take real parts, using the following
estimates with $\psi$ and $\overline\psi$.

\subsection{The change of variables in the convolution}

Fix a summand and abbreviate its subgroup kernel by $H_K$. For
$k'=(w,b)\in K$ write
$$
A(T,S)^{-1}k'A(T,S)
=\Theta_{T,S}(k')\exp [w,Tv+S_1]_E ,
$$
where $S_1$ is the first layer component of $S$. This formula follows
by expanding the two adjoints. The only contribution to $E$ is from the
first bracket of horizontal letters. All further brackets lie in $\kk$
by \eqref{eq:central}. Projection along the central factor defines an
automorphism $\Theta_{T,S}$ of $K$, since conjugation preserves
$\exp(\kk\oplus E)$ and fixes $E$. It fixes the horizontal projection
and is triangular with identity diagonal.

For $g=F_\ell(a,S,k_0,z)$ and $h=\exp(a'v)k'\exp c$ set $T=a-a'$.
The exact identity is
\begin{equation}\label{eq:quot}
h^{-1}g=A(T,S)\Theta_{T,S}(k')^{-1}k_0
\exp(z-c-[w,Tv+S_1]_E).
\end{equation}
The order of the first two exponentials in \eqref{eq:coord} is essential.
Using $\exp(av+S)$ in their place could produce a bracket of the
two transverse variables in \eqref{eq:quot}, even in step two.

Let $x$ be the horizontal projection of $k_0$ and define
$$
\Phi_w(T,Z)=\int H_K(w,b)
\psi\left(A(T,S)\Theta_{T,S}(k')^{-1}k_0\exp Z\right)\,db .
$$
By \eqref{eq:quot} the Fourier transform of $H_{\ell,\sigma}*\psi$
in $a,z$ is
\begin{equation}\label{eq:transform}
\ind_{\{\sigma\xi>0\}}\chi_\ell(\tau)
\int_W e^{-i\Pair{\tau}{[w,S_1]_E}}
\widehat{\Phi}_w\left(\xi+\Pair{\tau}{[w,v]_E},\tau\right)\,dw .
\end{equation}
Indeed the phase after setting $Z=z-c-[w,Tv+S_1]_E$ contains
$-iT(\xi+\Pair{\tau}{[w,v]_E})$. One can first truncate the dyadic
series for $H_K$. The estimates that follow are uniform in such truncations.

\subsection{Uniform decay after rescaling}

Set $R_w=1+|w|$, $R=1+|k_0|_K$ and
$$
a_w=\begin{cases}|w|^{1-k}&0<|w|\le1,\\ R_w^{1-d_0}&|w|>1 .\end{cases}
$$
For every Schwartz seminorm in $(T,Z)$ and every $N$,
\begin{equation}\label{eq:sch}
\|\Phi_w\|_{\cS,N_0}\lesssim_{N,N_0}
a_w(1+|x-w|+|S|+|k_0|_K/R_w)^{-N}.
\end{equation}
For $|w|\le1$, $k'$ stays in a fixed compact set. With
$l=\Theta_{T,S}(k')^{-1}k_0$ we have
$|A(T,S)l\exp Z|\sim |T|+|S|+|l|_K+|Z|^{1/2}$
by homogeneity. All derivatives of the coordinate changes have polynomial
growth, and $k_0$ is a polynomial function of $T,S,k',l$. The Schwartz
decay absorbs all these factors, and \eqref{eq:cone} yields $a_w$.

For $|w|>1$ change variables from $b$ to the higher coordinates of $l$.
The horizontal projection of $l$ is $x-w$ and the absolute Jacobian is
one by triangularity. Now a $T$ derivative can land on
$$
H_K\left(\Theta_{T,S}^{-1}(k_0l^{-1})\right).
$$
Choose dyadic $R_0\sim R_w$ and dilate all group and algebra variables
by $1/R_0$, with $T$ replaced by $T/R_0$. In these variables $k'$
lies in a fixed compact annulus on the support of $H_K$ and its
derivatives. Dyadic homogeneity gives the factor $R_0^{1-d_0}$.
For a truncated series the dilation shifts the interval of summation.
Only boundedly many terms meet the compact annulus and all their fixed
derivatives are uniformly bounded there.
More explicitly, writing tildes for dilations by $1/R_0$,
we have
$$
\delta_{1/R_0}\left(\Theta_{T,S}^{-1}(k_0l^{-1})\right)
=\Theta^{-1}_{T/R_0,\widetilde S}
(\widetilde k_0\widetilde l^{-1}) .
$$
We differentiate with $k_0,l,S$ fixed. The expression on the
right is a polynomial in the rescaled variables. Its $T$ derivatives gain the corresponding powers of $R_0^{-1}$
and cost at most polynomial factors in $1+|T|+|S|+|l|_K$. Indeed the
rescaled $k_0$ itself is a polynomial in the rescaled $T,S,k',l$ by
$k_0=\Theta_{T,S}(k')l$. This also bounds $|k_0|_K/R_w$ by a polynomial
in the same quantities. The Schwartz factor now has argument $A(T,S)l\exp Z$.
It absorbs all the polynomial losses while retaining arbitrary decay
in $T,Z,S,x-w$ after integration in the higher coordinates of $l$.
This proves \eqref{eq:sch}.

In \eqref{eq:transform} set $\omega=R_w\tau$ for each $w$. By the sign
restriction and \eqref{eq:sector},
$$
\left|\xi+\Pair{\tau}{[w,v]_E}\right|+|\tau|
\gtrsim|\xi|+|\omega| .
$$
Use smooth dyadic partitions $|\xi|\sim A$, $|\omega|\sim B$ away from
the two axes. After passing to fixed annuli the derivatives of the
angular cutoff are bounded and the sign is constant on each half of
the first annulus. Differentiating the exponential in
\eqref{eq:transform} costs at most a power of $1+B|S|$, since
$|w|/R_w\le1$. By \eqref{eq:sch} and the last frequency bound all
polynomial factors are absorbed in the available decay. Integration
by parts in both variables therefore bounds a piece of the inverse
transform, before integration in $w$, by
$$
C_{N,M} a_w(1+|x-w|+|S|+|k_0|_K/R_w)^{-N}
\frac{R_w^{-e} A B^e}
{(1+A+B)^M(1+A|a|)^M(1+B|z|/R_w)^M}.
$$
For $M$ large the sum of the fraction over $A,B$ is bounded by
$C R_w^{-e}(1+|a|)^{-1}(1+|z|/R_w)^{-e}$.
Indeed split the first denominator equally between $1+A$ and $1+B$,
then sum each series below and above the reciprocal spatial scale.
Both $R/R_w$ and $R_w/R$ are bounded by a constant times
$1+|x-w|+|k_0|_K/R_w$. For the second ratio use
$|w|\le|x|+|x-w|$. Absorbing these powers, integrating in $w$ and
using local integrability of $|w|^{1-k}$ gives
\begin{equation}\label{eq:final}
|H_{\ell,\sigma}*\psi(g)|\lesssim_N
\frac{R^{1-m}}{(1+|S|)^N(1+|a|)(1+|z|/R)^e}.
\end{equation}
The summable estimates justify the inverse transform for truncated
kernels. The truncations converge as tempered distributions and the
same estimates pass to convolution with $\psi$ by testing at each $g$.

For the $r$th power of \eqref{eq:final} integration in $z$ costs $CR^e$,
and the $a$ and $S$ integrals are bounded since $r>1$ and $N$ is
arbitrary. A dyadic shell at radius $R$ in $K$ has volume $O(R^{d_0})$.
The resulting exponent is
$$
(1-m)r+e+d_0=(1-m)r+m<0
$$
precisely when $p<m$. The strict inequalities permit nearby exponents
and a small power weight in $|g|$. In fact choose $\gamma>0$ with
$
(1-\gamma)r>1,\quad (e-\gamma/2)r>e,\quad
(1-m+\gamma)r+m<0 .
$
Use $|g|\lesssim |a|+|S|+|k_0|_K+|z|^{1/2}$ and set $z=Rz'$.
The three inequalities ensure integrability in $a$, in $z'$ and over
the subgroup shells, respectively. Each summand is estimated in its own
coordinates \eqref{eq:coord} before summing their norms. Hence
\eqref{eq:integrability} holds and Lemma~\ref{le:failure} proves the
remaining necessity in Theorem~\ref{th:all}.

\subsection{An angular kernel for isotropic planes}

When $W$ is an isotropic $k$-plane in $\HH^d$, there is a second kernel
with decay of order $k$ in all the paired horizontal variables together.
Complete an orthonormal basis of $W$ and its symplectic partners to a
unitary frame. Write $x,y\in\R^k$ for these paired coordinates and
$u\in\R^{2d-2k}$ for the other horizontal coordinates. Adding
$x\cdot y/2$ to the exponential central coordinate gives the law
\begin{equation}\label{eq:law}
(x,y,u,z)(x',y',u',z')
=(x+x',y+y',u+u',z+z'+x\cdot y'+\omega_0(u,u')/2),
\end{equation}
where $\omega_0$ denotes the remaining symplectic form.
Thus $X_i=\partial_{x_i}$. A fundamental solution on $W$ alone
would only give the obstruction for $p<k$.

Use $e^{-i(y\cdot\eta+z\tau)}$ in the partial Fourier transform.
Choose $\vartheta\in C_c^\infty((1/2,2))$ with
$\int_{\mathbb S^{k-1}}\vartheta(e\cdot v)\,dS(e)=1$
for each unit vector $v$, using counting measure for $k=1$.
A hat on a nonzero vector below denotes its unit direction. Define
\begin{equation}\label{eq:angular}
\mathcal F_{y,z}H(x,\eta,u,\tau)=
\frac{x}{|x|^k}
\vartheta(\widehat x\cdot\widehat\eta\,\operatorname{sgn}\tau)\delta_0(u).
\end{equation}
Here $\mathcal F_{y,z}$ denotes just the partial transform.
The values on the frequency axes are immaterial. This defines
a tempered distribution since the factor in $x$ is locally integrable.
Dilation gives degree $1-Q$ in the original variables. In polar
coordinates of $x$, integration by parts in the radial variable gives
unit flux for almost every $(\eta,\tau)$. This proves \eqref{eq:fund}.

The partial Fourier transform of $L=H*\psi$ is
\begin{equation}\label{eq:angularconv}
\int_{\R^k}\frac{w}{|w|^k}
\vartheta(\widehat w\cdot\widehat\eta\,\operatorname{sgn}\tau)
\mathcal F_{y,z}\psi(x-w,\eta+w\tau,u,\tau)\,dw .
\end{equation}
In fact the central coordinate in the left quotient is
$z-z'-w\cdot(y-y')$. This gives the plus sign in $\eta+w\tau$.
One may first truncate the $w$ integral and pass to the limit on
Schwartz tests.

Let $R=1+|w|$ and $\sigma=R\tau$. On the support of the angular factor
and its derivatives we have
$$
|\eta+w\sigma/R|+|\sigma|/R\gtrsim|\eta|+|\sigma| .
$$
Split $|\eta|\sim a$, $|\sigma|\sim b$ into dyadic annuli.
After rescaling to fixed annuli, any prescribed finite number of
derivatives of the two factors following $w/|w|^k$ in
\eqref{eq:angularconv} are bounded by
$C_M(1+|x-w|+|u|)^{-M}(1+a+b)^{-M}$ for every $M$. Indeed the
rescaled angular derivatives are uniformly bounded, and the factors
from differentiating the Schwartz function grow at most polynomially
in $a+b$. Thus the inverse transform on the two annuli is bounded by
$$
\frac{C_M a^k b}{R}\,
\frac{(1+|x-w|+|u|)^{-M}}
{(1+a+b)^M(1+a|y|)^M(1+b|z|/R)^M}.
$$
Sum first in $a,b$, using $1+a+b\ge((1+a)(1+b))^{1/2}$.
The two sums give factors $(1+|y|)^{-k}$ and
$(1+|z|/R)^{-1}$ for sufficiently large $M$.
Finally integrate against $|w|^{1-k}\,dw$. Since
both $R/(1+|x|)$ and $(1+|x|)/R$ are bounded by
$1+|x-w|$, we get
\begin{equation}\label{eq:iso}
|L(x,y,u,z)|\lesssim_M
\frac{(1+|x|)^{-k}(1+|y|)^{-k}(1+|u|)^{-M}}
{1+|z|/(1+|x|)} .
\end{equation}
Here the $w$ integral near zero uses local integrability, and outside
the unit ball $|w|^{1-k}/R\lesssim R^{-k}$. The displayed bounds
also justify the inverse transform by summing the localized pieces.
Integration of the $r$th power in $z$ costs a factor $C_r(1+|x|)$.
The remaining integral in $x$ of the majorant converges precisely under the
condition $kr>k+1$, equivalent to $p<k+1$. Strictness permits a small
positive power weight and exponents on both sides of $r$. This proves
\eqref{eq:integrability}.

In particular for $k=d=1$ the multiplier \eqref{eq:angular} equals
$\tfrac12(\operatorname{sgn} x+\operatorname{sgn}\eta\operatorname{sgn}\tau)$.
The bound in \eqref{eq:iso} becomes
$$
|H*\psi(x,y,z)|\lesssim
\frac{1}{(1+|y|)(1+|x|+|z|)} .
$$
This permits $r=4$, giving failure at $p=4/3$, $s=3$ and $q=2$
in both scales for every horizontal line in $\HH^1$.

\section{Bounded representatives for forms}\label{sec:formproof}
\subsection{An estimate with a projection error}

\begin{proposition}\label{pr:graph}
Let $P$ be a homogeneous order zero operator as in
Lemma~\ref{lem:operator}. Fix an orthonormal basis of $\mathcal V$. For each basis vector $v$ suppose there is
a Schwartz test $\phi_v$ with $\phi_v(1_G)=v$ such that for every
left translate and dilate $w$ of this test,
$\Pair f w=\Pair{Pf}w$ for $f\in\cS_0$.
Then for $f\in\cS_0(G,\mathcal V)$ we have
\begin{align}
\|f\|_{\F^{-s}_{r,1}}&\lesssim \|f\|_1+
\|Pf\|_{\F^{-s}_{r,\infty}},\label{eq:graph}\\
\|f\|_{\B^{-s}_{r,t}}&\lesssim \|f\|_1+
\|Pf\|_{\B^{-s}_{r,t}},\quad 1\le t\le\infty.\label{eq:bes}
\end{align}
\end{proposition}

\begin{proof}
Fix one residue class and window as in Section~\ref{sec:grid}.
For an interior anchor $z_R$ in a level $j$ parent take
$w(x)=\phi_v(\delta_{2^{l_j}/\rho}(z_R^{-1}x))$ with fixed small $\rho>0$.
Use the restrictions to the parent as local tests. Their supremum
bounds are independent of $\rho$. Choose $\alpha,\tau,D$ before
$\rho$ as in Lemma~\ref{le:select}, and $L$ only after $\rho$, since
$B_0=O(\rho^{-1})$. For $x\in C$ the full pairing satisfies
\begin{equation}\label{eq:full}
|C|^{-1/r}|\Pair f w|
\lesssim_\rho\sum_i 2^{-c|i-l_j|}
\cM(2^{-is}|\Delta_i P f|)(x).
\end{equation}
Expand $Pf=\sum_i\Delta_i^2 Pf$. For $i\ge l_j$ bound $|\Delta_i w(y)|$ by
$C_{\rho,N} 2^{-N(i-l_j)}(1+2^{l_j} d(y,z_R))^{-Q-2}$ by Taylor expansion
of the scaled test against the vanishing moments of the finer kernel.
After dilation to level $l_j$ each Taylor remainder gains $2^{-N(i-l_j)}$,
and any polynomial weights are absorbed by the two Schwartz factors. For $i<l_j$ use instead
$C_\rho 2^{Q(i-l_j)}(1+2^i d(y,z_R))^{-Q-2}$ by convolution of the
two decaying functions. For $i\ge l_j$, integration against $|\Delta_i Pf|$ therefore
costs at most $C_{\rho,N}2^{-(N-s)(i-l_j)}$ times the maximal
function in \eqref{eq:full} after multiplication by $|C|^{-1/r}$.
For $i<l_j$ the factor is $C_\rho 2^{-s(l_j-i)}$.
Choose $N>s$.

For compactly supported tests there is no difference between the full
and local pairings once $\rho$ is small. For general Schwartz tests
the difference after normalization is bounded on $C$ by
\begin{equation}\label{eq:tailtest}
C\beta\,\cM(H_j+W_j)(x)
\end{equation}
for arbitrarily small $\beta$ by choosing $\rho$ after $\tau$.
To see this, on each other tile $C'$ of level $j$,
$d(y,z_R)\ge\tau 2^{-l_j}$. On this tile, $\sup|w|+2^{-l_j}\Lip(w)$ is bounded by
$C\beta(1+2^{l_j} d(z_{C'},z_R))^{-Q-2}$. For pairs at distance below
$\tau 2^{-l_j}/3$ use an almost minimizing path staying outside the
half-radius ball, and for larger distances use the two endpoint
values. The bounds follow from Schwartz decay, including the factor
$\rho^{-1}$ in the derivative. Now apply \eqref{eq:lip} at depth
zero on $C'$ and sum. This step uses only the restriction of a test,
without requiring that any truncation be in the range of a projection.

For the first assertion use \eqref{eq:stack} on the selected tiles
in $J$, where $a_C\le b_C/\alpha$. Indeed
$\sum_{C\in\cA}a_C^r=\int\sum_{C\in\cA}h_C^r\ind_C
\le\|\sum_{C\in\cA}h_C\ind_C\|_r^r$.
The supremum of the right side
of \eqref{eq:full} is bounded by $C_\rho$ times the maximal function
of $\sup_i 2^{-is}|\Delta_i Pf|$. The supremum in \eqref{eq:tailtest}
has norm at most $C\beta(T^{1/r}+A)$. Thus
$$
\sum_{C\in\cA,\ j(C)\in J}a_C^r
\lesssim C_\rho\|Pf\|_{\F^{-s}_{r,\infty}}^r
+C\beta^r T+C A^r .
$$
Choose $\beta$ small enough to absorb its term in \eqref{eq:t}.
This is possible before choosing $L$, since the leading constant
there is independent of the Lipschitz bound. Use \eqref{eq:rec},
take expectations, sum over residues and enlarge $J$ to prove \eqref{eq:graph}.

For \eqref{eq:bes}, the $\ell^r$ norm of the $b_C$ at level $j$
is at most
$$
C_\rho\sum_i2^{-c|i-l_j|}2^{-is}\|\Delta_i Pf\|_r
+C\beta(M_j+\|W_j\|_r).
$$
Apply \eqref{eq:tm}, absorb the term with $M_j$ and use
\eqref{eq:rec} on each level. The left side of the spectral bound is
deterministic, so taking $\mathcal N_t$ just gives its $\ell^t$
norm, also when $t=\infty$. Sum over residues and exhaust the levels.
\end{proof}

\subsection{A projection criterion}

Suppose $D$ has homogeneous order $\nu>0$ and there are operators
$P,H$ as in Lemma~\ref{lem:operator}, of orders $0,-\nu$ respectively,
with
\begin{equation}\label{eq:algebra}
P=P^*=P^2,\quad DP=0,\quad I-P=HD
\quad\text{on }\cS_0 .
\end{equation}
Assume $P$ has the tests of Proposition~\ref{pr:graph}.
These identities extend by transposition to homogeneous distributions.
For $U$ as in Theorem~\ref{th:forms}, write $U_0=(I-P)U$. Then
$$
DU_0=DU,\quad
\|U_0\|_{\calX^s}\lesssim\|DU\|_{\calX^{s-\nu}}.
$$
For the Triebel--Lizorkin case and $f\in\cS_0$, use reconstruction
and \eqref{eq:graph} to obtain
$$
|\Pair{U_0}f|\lesssim \|U_0\|_{\F^s_{p,\infty}}
\left(\|f\|_1+\|(2^{-js}\Delta_j Pf)_j\|_{L^r(\ell^\infty)}\right).
$$
The sequence is in $L^r(c_0)$ by rapid decay of the annular pieces
on tests. Extend from the image of
$f\mapsto(f,(2^{-js}\Delta_j Pf)_j)$ to $L^1\oplus L^r(c_0)$.
The extension gives a bounded $Y$ and $v\in L^p(\ell^1)$ with the
same norm bound. Indeed the coordinate densities of the second
functional have an $L^p$-bounded sum of absolute values, by testing
each finite list against its phases times a common nonnegative
function. It follows on $\cS_0$ that
$$
U_0=Y+P V,\quad V=\sum_j 2^{-js}\Delta_j^* v_j,\quad
\|Y\|_\infty+\|PV\|_{\F^s_{p,1}}\lesssim\|U_0\|_{\F^s_{p,\infty}} .
$$
Here we used synthesis and Lemma~\ref{lem:operator}. The inclusions
at fine indices $1,q,\infty$ give the required estimate for $Y$.
For Besov spaces use \eqref{eq:bes} with $t=q'$. The second space
for extension is $\ell^t(L^r)$ if $t<\infty$ and $c_0(L^r)$ otherwise.
In either case $v\in\ell^q(L^p)$. The same argument with this norm
gives $Y\in L^\infty\cap\B^s_{p,q}$. The closed correction leaves
$DY=DU$, also in distributions by Section~\ref{sec:analytic}.

When $q<\infty$, given a bounded solution $Y$, choose $N$
so that $\|D(Y-S_NY)\|_{\calX^{s-\nu}}\le\|DU\|_{\calX^{s-\nu}}/2$.
Apply the bounded result again to $Y-S_NY$ and repeat. A zero
residual requires no further terms. The sum of the resulting
truncations converges absolutely in $C_0$ and $\calX^s$, and its
derivative is $DU$ by geometric decay of the residuals. This
argument does not move $D$ through a spectral cutoff.

\subsection{The Rumin differential}

In the remainder of this section $G=\HH^n$ and $Q=2n+2$.
We use the Rumin bundles $E_0^h$ in a left-invariant frame and the
operators $D_h=\dc:E_0^h\to E_0^{h+1}$. We recall the precise
structural input from Ciatti, Franchi and Sire \cite{CFS}.
The order is $\nu_h=1+\ind_{\{h=n\}}$. For $1\le h\le 2n$ define
$$
A=D_{h-1}D_{h-1}^*,\quad B=D_h^*D_h,\quad
\mu=\begin{cases}4&h=n,n+1,\\ 2&\text{otherwise}.\end{cases}
$$
The Rumin Laplacian is
$L_h=A^\alpha+B^\beta$, with
$\alpha=\mu/(2\nu_{h-1})$ and $\beta=\mu/(2\nu_h)$.
Both exponents are integers and $AB=BA=0$.

We use the fundamental solution, Liouville theorem and convolution
on the zero-moment Schwartz space of~\cite[Theorem~3.6,
Propositions~3.7 and~B.10]{CFS}.
The right inverse $G_h$ has a matrix kernel smooth away from the
identity, homogeneous of degree $\mu-Q$ when $\mu<Q$. If $\mu=Q$,
which occurs for $n=1$ and $h=1,2$, the kernel has logarithmic
growth and its first horizontal derivatives are homogeneous of
degree $-1$. The difference between the kernel at $\delta_b x$ and
at $x$ therefore has zero horizontal derivatives away from the
identity. By the bracket relation and connectedness the difference
is a constant matrix. The dilation law makes it a constant matrix
times $\log b$. This is the logarithmic kernel class of \cite{CFS}.
The kernel and its adjoint preserve $\cS_0$ under convolution.
Continuity there follows from the closed graph theorem since convergence
in the Schwartz topology implies convergence after convolution in
tempered distributions.
On this space $L_hG_h=I$ and $G_hL_h=I$ since the difference from
a left inverse is a polynomial in $\cS_0$ by the Liouville theorem.
This argument removes the possible constant ambiguity in dimension
three. The inverse is self-adjoint on tests, commutes with $A,B$
and has order $-\mu$ by uniqueness. Consequently
\begin{equation}\label{eq:rumin}
P=A^\alpha G_h,\quad I-P=G_h B^\beta,\quad
H=G_h B^{\beta-1}D_h^*
\end{equation}
satisfy \eqref{eq:algebra} with $D=D_h$. Indeed $D_h A=0$,
$A^\alpha B^\beta=0$, and $G_h$ commutes with $A$ and $B$
since both commute with $L_h$ on $\cS_0$.

We construct the tests directly. Recall from the comparison of
complexes in \cite[Theorem~A.9]{CFS} that $J=\Pi_0\Pi_E$ takes de Rham forms
to Rumin forms, satisfies $\dc J=J\dd$ and acts as the identity
on $E_0$. Here $\Pi_E$ is the differential projection onto the
de Rham subcomplex and $\Pi_0$ is the fiberwise projection onto
$E_0$. The identities follow from $\dc=\Pi_0\dd\Pi_E$,
$\Pi_E\Pi_0\Pi_E=\Pi_E$, $\Pi_0\Pi_E\Pi_0=\Pi_0$ and
$\dd\Pi_E=\Pi_E\dd$.

Each left-invariant basis form $v\in E_0^h$ is de Rham closed.
Up to degree $n$ the forms are horizontal primitive forms.
Above degree $n$ they are $\theta\wedge\gamma$ with
$\dd\theta\wedge\gamma=0$, where $\theta$ denotes the contact form.
The dilation weight is $w_h=h+\ind_{\{h>n\}}>0$.
For the Euler field $\mathcal E$ of the dilations, Cartan's identity
gives $\dd(\iota_{\mathcal E}v)=w_h v$. Thus
$b=J(\iota_{\mathcal E}v/w_h)$ satisfies $D_{h-1}b=v$.
With a compactly supported smooth cutoff $\chi$ equal to one near
the identity, the test $D_{h-1}(\chi b)$ takes the value $v$ there
and is $D_h$-closed. Here translations and dilations act on the
coefficients in the invariant frame and preserve closedness.
For every such test $\phi$ and $f\in\cS_0$,
$$
\Pair{Pf}\phi=\Pair{G_h f}{A^\alpha\phi}
=\Pair{G_h f}{L_h\phi}=\Pair f\phi .
$$
This calculation does not require all moments of the compact test to
vanish. Proposition~\ref{pr:graph} and \eqref{eq:algebra} prove the
Rumin assertion, including $h=n$ with $\nu=2$.

\subsection{The restriction in degree zero}

In degree zero an estimate of the form \eqref{eq:forms} would imply
a uniform bound on the oscillation of smooth decaying functions
in the critical norm. Indeed $\dc$ is the horizontal gradient, and
its kernel on functions consists of constants by bracket generation.
Take an annular convolution kernel $\varphi$ with $\varphi(1_G)=1$,
obtained by normalizing the kernel of $\Delta_0^2$, whose value there
is $\|\psi\|_2^2>0$. For $u_N=\sum_{j=1}^N\varphi\circ\delta_{2^j}$
the oscillation is at least $N$. Only boundedly many adjacent
frequency pieces contribute at each level, so
$\|u_N\|_{\B^s_{p,q}}\lesssim N^{1/q}$.
For $\F^s_{p,1}$, the pointwise sum of weighted pieces is bounded by
$$
C\sum_{j=1}^N2^{js}(1+2^j|x|)^{-Q-1}.
$$
On $2^{-l-1}<|x|\le2^{-l}$ the $L^p$ norm of each summand is bounded
by $C2^{(j-l)s}(1+2^{j-l})^{-Q-1}$. Discrete Young gives
$\|u_N\|_{\F^s_{p,1}}\lesssim N^{1/p}$. Lemma~\ref{lem:operator}
now excludes \eqref{eq:forms} at degree zero in the whole
Triebel--Lizorkin range and in Besov spaces for $q>1$.
For $\B^s_{p,1}$ the embedding into $C_0$ applies, and
$u=\cL^{-1}\nabla_H^*\nabla_Hu$ modulo polynomials gives the required
bound by the gradient. Here $\cL^{-1}$ acts on $\cS_0$ by
\cite[Lemma~8.4]{HRRV} and Lemma~\ref{lem:operator} applies to it.

\subsection{The tangential Cauchy--Riemann operators}

Use complex coordinates $z=x+iy$ and the central coordinate $u$
in the symmetric law. Write $T=\partial_u$,
$$
X_j=\partial_{x_j}-y_jT/2,\quad Y_j=\partial_{y_j}+x_jT/2,\quad
Z_j=(X_j-iY_j)/2,\quad \bar Z_j=(X_j+iY_j)/2 .
$$
Here $\cL=-\sum_j(X_j^2+Y_j^2)$. On complex $(0,h)$-forms,
exterior multiplication by $d\bar z_j$ is denoted by $\varepsilon_j$
and its adjoint by $\iota_j$. Let
$\delta=\db=\sum_j\varepsilon_j\bar Z_j$ and
$\delta^*=-\sum_j\iota_j Z_j$. Using
$[Z_i,\bar Z_j]=i\delta_{ij}T/2$ and the anticommutation relations,
we get, for $S=-iT$,
\begin{equation}\label{eq:box}
\Box_h=\delta^*\delta+\delta\delta^*
=\tfrac14(\cL+(n-2h)S)I .
\end{equation}
To check the sign in \eqref{eq:box}, expand both products before
taking the central Fourier transform. We obtain
$$
\begin{aligned}
\Box_h
&=-\sum_j Z_j\bar Z_j+\sum_{i,j}\varepsilon_j\iota_i[Z_i,\bar Z_j]\\
&=\tfrac14(\cL-inT)+\tfrac{i}{2}T\sum_j\varepsilon_j\iota_j
 =\tfrac14(\cL-i(n-2h)T),
\end{aligned}
$$
since $\sum_j\varepsilon_j\iota_j$ counts the indices of each basis form.
For $D=\delta$ or $\delta^*$ on the indicated source degree let
$B=D^*D$, $A=\Box_h-B$. Then $AB=BA=0$. Both operators commute
with $\Box_h$ and $S$, hence with $\cL$ on this degree.

Under the central Fourier transform with phase $e^{-iu\tau}$,
conjugation by multiplication by $e^{i\tau x\cdot y/2}$ reduces
the horizontal fields to $\partial_{x_j}$ and
$\partial_{y_j}+i\tau x_j$. Fourier transformation in $y$ gives
the oscillator $-\Delta_x+|\eta+\tau x|^2$.
For $\tau\ne0$ this has the Hermite basis with levels
$\lambda=(2l+n)|\tau|$, $l\ge0$. The exceptional fiber $\tau=0$
has measure zero in this $L^2$ decomposition. The transformed
operators $A,B$ do not differentiate $\eta,\tau$ and preserve
the finite-dimensional levels. On each level $A,B$ are nonnegative
matrices with sum $(\lambda+(n-2h)\tau)I/4$. They both vanish when
this scalar is zero.

On the compact set $\{\pm(2l+n)^{-1}:l\ge0\}\cup\{0\}$ take
$g_h(v)=4/(1+(n-2h)v)$ except at a pole, where we set it equal
to zero. The only possible pole in the set is isolated, so these
values admit a smooth compactly supported extension. Define
$$
G_h=\cL^{-1}g_h(S/\cL),\quad P=I-BG_h,\quad H=G_hD^* .
$$
Indeed, write $b=(\lambda+(n-2h)\tau)/4$ on a Hermite level.
For $b>0$ we have $G_h=b^{-1}I$ and $B^2=B(A+B)=bB$.
Thus $BG_h$ is the orthogonal projection onto the range of $B$,
whose orthogonal complement is $\ker D$ by $\Pair{Bv}v=\|Dv\|^2$.
For $b=0$ we have $D=0$ on that level, so $P=I$ there as required.
Consequently $P$ is an $L^2$ orthogonal projection. Moreover $B$
commutes with the scalar $G_h$ on every level, giving $I-P=HD$
on tests once the mapping properties below are established.

We verify regularity of this relative inverse. For a smooth cutoff
$\chi$ compactly supported in $(0,\infty)$, the multiplier
$\chi(\lambda)\lambda^{-1}g_h(\tau/\lambda)$ is a smooth function
supported in a compact rectangle away from $\lambda=0$. Expand it
into a double Fourier series on a larger rectangle and multiply
by separate smooth cutoffs there, retaining the original function.
Each term composes a smooth annular multiplier in $\cL$ with a
Schwartz convolution along the center. The annular kernel is in
$\cS_0$ by \cite{Hul,HRRV}, and central convolution preserves this
space by the polynomial moment identities. The seminorms of these
kernels grow at most polynomially in the Fourier series indices.
For the annular factor this follows from continuity of the kernel
map on a fixed compact support by the closed graph theorem, using
$L^2$ spectral convergence to identify its graph. For the central
factor it follows from translation of a fixed Schwartz function.
Rapid coefficient decay proves the assertion for $\chi(\cL)G_h$.

Dilation gives $G_h$ order $-2$. To reconstruct it on $\cS_0$,
sum $G_h\Delta_j(\Delta_j f)$. The first kernel is a fixed normalized
dilate times $2^{-2j}$. Every fixed Schwartz seminorm for its
convolution grows at most exponentially in $|j|$, and the seminorms
of $\Delta_j f$ decay faster than any such exponential by moment
cancellation at both ends. The sum converges continuously in $\cS_0$.
Self-adjointness follows on the Hermite levels. The remaining
operators and their adjoints preserve $\cS_0$ by composition, so
Lemma~\ref{lem:operator} applies.

For $\delta$ in degree $h\ge1$, take a basis form $d\bar z_I$.
For $j\in I$ a local primitive is
$\pm\bar z_j d\bar z_{I\setminus\{j\}}$. For $\delta^*$ in
degree $h<n$ take $j\notin I$ and use
$\pm z_j d\bar z_{I\cup\{j\}}$. Cut off these primitives before
applying the differential. Since $\delta^2=(\delta^*)^2=0$, these compact tests belong
to $\ker D$. To see directly that $P$ fixes one such test $\phi$,
pair $B\phi=0$ with each Hermite vector in the transformed variables.
The transformed test is Schwartz in $x$ for fixed $(\eta,\tau)$,
so one can move $B$ to the Hermite vector by integration by parts.
Since $B$ preserves the level, the projection of $\phi$ onto
each level is in the kernel of the corresponding matrix $B$.
It follows that $P\phi=\phi$ in $L^2$. The same holds for their translates
and dilates.

For $\delta$ on functions take $\chi\in C_c^\infty((1,2))$ of
integral one and use the test
$$
\phi(z,u)=\int\chi(\lambda)
\exp(-i\lambda u-\lambda |z|^2/4)\,d\lambda .
$$
It equals one at the identity, is Schwartz by integration by parts
and has all moments zero by its central Fourier support.
Since $\bar Z_j=\partial_{\bar z_j}+iz_jT/4$, it satisfies
$\bar Z_j\phi=0$. For $\delta^*$ in degree $n$ take its complex
conjugate times the top basis form. These are precisely the
noncompact tests allowed by \eqref{eq:tailtest}. The projection
criterion now proves \eqref{eq:forms} for both complex operators.
The continuous version follows by the iteration above.
This completes the proof of Theorem~\ref{th:forms}.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}